\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{pgfplots}
\pgfplotsset{compat=1.16}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Havret's positive-root conjecture for random matrix products and the detection of rare hidden excursions},
  pdfauthor={John Tripodo},
  pdfkeywords={Lyapunov exponent, random matrix product, perpetuity, implicit renewal theory, hidden Markov model, Le Cam distance, signal detection}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}{Example}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\di}{\mathrm d}
\newcommand{\hb}{\bar h}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\KL}{KL}
\newcommand{\lean}[1]{{\small\nolinkurl{#1}}}

\title{Havret's positive-root conjecture for random matrix products\\
and the detection of rare hidden excursions}
\author{John Tripodo}
\date{December 23, 2026 (revised)}

\begin{document}
\maketitle

\begin{abstract}
For products of the random $2\times2$ matrices of Derrida and Hilhorst, we study the remainder
of the regular expansion of the Lyapunov exponent $\lambda(t)$ in weak coupling $t$.
Here $\kappa>0$ solves $\E A^\kappa=1$, and $A\ge0$ is the random multiplier. For nonconstant $A$
with $\log A$ nonarithmetic given $A>0$, we compute the coefficient of that remainder at scale
$t^\kappa$ for noninteger $\kappa$ and at scale $t^\kappa\log(1/t)$ for integer $\kappa$.
The coefficients are respectively $\pi J/\sin(\pi\kappa)$ and $(-1)^{\kappa+1}J$, where
$J=\Delta^2/(\kappa\mu)$, $\Delta$ is a perpetuity moment increment, and
$\mu=\E[A^\kappa\log A]$. The coefficient is nonzero exactly when $\mu<\infty$; when $\mu=\infty$
it is zero, so the remainder is little-$o$ at the stated scale, without identifying its first
nonzero order in general. This settles the positive-root part of Havret's Conjecture~1.2:
it holds when $\mu<\infty$ but fails as stated for $\mu=\infty$.
A separate integer-root theorem replaces $\log(1/t)/\mu$ by a renewal function, also for arithmetic
laws and infinite tilted means, with error $O(t^\kappa)$. For one explicit infinite-mean law
we determine the smaller leading order and its constant.

In the finite-mean setting, the same factor $\Delta^2/\mu$ (with regime-specific prefactors) governs
the heavy Poisson and critical Gaussian detection limits; the regular Gaussian regime instead has a
variance-based information constant and requires no positive moment root. The explicit infinite-mean
example has a separate smaller-order coefficient. We study the following detection problem. A hidden Markov chain enters a burst with small
probability $h\eps$ per step and stays in it with probability $q$. Let $f_0$ and $f_1$ be
the laws of the readings outside and inside a burst, and set $A=q\,\di f_1/\di f_0$ under $f_0$. We find the sample size at
which bursts become detectable and the limit of the experiment in Le Cam distance, uniformly on
bounded $h$-intervals. If $\E_0A^2<1$, the sample size is of order $\eps^{-2}$ and the limit is
Gaussian. Otherwise assume a root $1<\kappa\le2$, $\mu<\infty$ and the nonarithmetic condition. For
$\kappa<2$ the order is $\eps^{-\kappa}$ and the limit is Poisson; for $\kappa=2$ it is
$\eps^{-2}/\log(1/\eps)$ and the limit is Gaussian. We derive the minimax testing error, and we
recover the limiting relative entropy independently from the matrix recursion. The central statements are verified in Lean with the corrected Poisson specification, as described in
Section~\ref{sec:lean}.
\end{abstract}



\section{Introduction}

\subsection{A singular Lyapunov exponent}

Let $A,A_1,A_2,\dots$ be iid nonnegative random variables. For $0<t<1$ put
\begin{equation}\label{eq:matrix}
M_t(A)=\begin{pmatrix}1&\sqrt t\\ \sqrt t\,A&A\end{pmatrix}
\end{equation}
and let $\lambda(t)$ be the top Lyapunov exponent of the product $M_t(A_n)\cdots M_t(A_1)$. These
matrices appear in the random-field Ising chain and in the McCoy--Wu model \cite{McCoyWu}. Derrida
and Hilhorst \cite{DerridaHilhorst} studied the weak-coupling limit $t\downarrow0$. At $t=0$ the
matrices are diagonal and the exponent is $\max(0,\E\log A)$. If $\E\log A<0$ but $A$ exceeds $1$
with positive probability, there is typically a unique $\kappa>0$ with
\begin{equation}\label{eq:root}
\E A^\kappa=1 .
\end{equation}
Derrida and Hilhorst predicted that $\lambda(t)$ then has a regular expansion in powers of $t$ up to
order $t^\kappa$, where a singular term appears.

Rigorous results came in two parts. Genovese, Giacomin and Greenblatt
\cite{GenoveseGiacominGreenblatt} proved $\lambda(t)\sim C\,t^\kappa$ for $0<\kappa<1$, assuming a
$C^1$ density with compact support bounded away from zero, and gave a power-saving error. Their constant is expressed through
two invariant measures and their tail constants. Havret \cite{Havret} proved the regular expansion for all
$\kappa$ with bounds of matching sign on the remainder, and stated the conjecture that the singular
term is exactly $t^\kappa$ or $t^\kappa\log(1/t)$ with a nonzero constant. He noted that the
constant is difficult to compute. Giacomin and Greenblatt \cite[Sec.~1.6]{GiacominGreenblatt} also
leave the subleading singularity open. The balanced case $\E\log A=0$, where
the exponent vanishes like $1/\log(1/t)$, is a separate problem and has been treated in
\cite{GiacominGreenblatt,CollinEtAl}.

Theorem~\ref{thm:matrix} gives the coefficient at the specified singular scale for every covered
positive nonarithmetic moment root $\kappa$, with an explicit constant that may vanish.
Let
\begin{equation}\label{eq:perp}
X=\sum_{i\ge1}\prod_{l=1}^{i}A_l
\end{equation}
be the perpetuity generated by the multipliers and define
\begin{equation}\label{eq:J}
\Delta=\E\bigl[(1+X)^\kappa-X^\kappa\bigr],\qquad
\mu=\E[A^\kappa\log A],\qquad J=\frac{\Delta^2}{\kappa\mu}.
\end{equation}
The remainder coefficient is $\pi J/\sin(\pi\kappa)$ at scale $t^\kappa$ when $\kappa\notin\N$
and $(-1)^{\kappa+1}J$ at scale $t^\kappa\log(1/t)$ when $\kappa\in\N$. If $\mu=\infty$,
$J=0$ and only a little-$o$ remainder at the stated scale follows from Theorem~\ref{thm:matrix}.

For integer $\kappa$, Theorem~\ref{thm:renewal} removes both conditions on the law. For arithmetic $\log A$ and for $\mu=\infty$ as well, the factor $\log(1/t)/\mu$ is replaced by a renewal function
and the error is $O(t^\kappa)$. For $A>0$, Havret \cite[Theorem~A(2)]{Havret} proved that the signed remainder after the regular
powers dominates every fixed multiple of $t^\kappa$ and is $O(t^\kappa\log(1/t))$ (his coupling is $\sqrt t$).
Theorem~\ref{thm:renewal} adapts this conclusion, allowing $A=0$, and gives an explicit renewal asymptotic.

\subsection{Detecting rare bursts}

The second problem looks unrelated. A sensor records independent noise with law $f_0$. Occasionally
a hidden system switches on. It starts a burst with small probability $a=h\eps$ per unit time, and
during a burst the readings have law $f_1$. The burst continues with fixed probability $q$ at each
step. How many observations are needed to tell whether bursts occur at all?

A burst contributes to the likelihood through products of the ratios $r=\di f_1/\di f_0$ along its
length, weighted by the survival probability $q$. The relevant multiplier is therefore $A=q\,r$
under $f_0$. If $\E_0 A^2<1$, the detection scale is $\eps^{-2}$. Suppose instead that
$\E_0 A^\kappa=1$ for $1<\kappa\le2$, that $\log A$ is nonarithmetic given $A>0$, and that
$\E_0[A^\kappa\log A]$ is finite. For $\kappa<2$ the scale is $\eps^{-\kappa}$ and the limiting evidence is a Poisson random
measure with infinitely many small marks. At $\kappa=2$ the scale is
$\eps^{-2}/\log(1/\eps)$ and the limit is Gaussian. Theorem~\ref{thm:detection} describes the full
experiment at these scales. Corollary~\ref{cor:risk} gives the best possible testing error.

\subsection{Why the two problems share a constant}

The likelihood of a hidden Markov record is itself a product of random $2\times2$ matrices. In
suitable coordinates it follows the same recursion, with a multiplier close to $A$ and coupling
$t\approx ca$, where $c=(1-q)/q$ (Section~\ref{sec:entropy}). The rate of relative entropy between
pure noise and a record with bursts is therefore given by the Lyapunov exponent for that multiplier.
In the heavy and critical regimes the terms of order $a$ cancel, and the leading term is the singular
term of $\lambda(t)$ with its sign reversed. The detection theorem is proved separately, by cutting
the record into nearly independent blocks, and it gives the same constants
(Section~\ref{sec:agreement}).

In the heavy and critical regimes, both routes meet $\Delta$ twice. The probability that the perpetuity is large contributes the
constant $C=\Delta/(\kappa\mu)$ of Kesten and Goldie. The cluster that follows a large value contributes a
second factor $\Delta$, and $C\Delta=J$. For $\kappa\in(0,1)\cup(1,2)$, under the stable-limit
hypotheses of Bartkiewicz, Jakubowski, Mikosch and Wintenberger \cite[Sec.~4.3]{Bartkiewicz}, the
second factor is the positive cluster index of Mikosch and Wintenberger \cite{MikoschWintenberger}
in the marginal-tail normalization. The regular Gaussian variance constant in \eqref{eq:info} does not
use this positive-root factor, and the explicit infinite-mean example of Corollary~\ref{cor:renewal}(c)
has a separate coefficient at its smaller scale.

\subsection{Method}

The Lyapunov exponent is $\E\log(1+Y_t)$ for the stationary solution of a random M\"obius recursion.
For $\kappa>1$ the first terms of its expansion are regular powers that hide the singular one. We
add a polynomial coboundary to $\log(1+y)$. It cancels these powers exactly and leaves a residual
that vanishes to order $\lceil\kappa\rceil$ at the origin. The power tail of $X$ then determines the
expectation of the residual through finitely many steps of the \emph{nonlinear} recursion, with an
error that decays geometrically in the number of steps. At zero coupling the $n$-step map is
explicit, the logarithms telescope, and the second copy of $\Delta$ is the limit of
$\E S_{n+1}^\kappa-\E S_n^\kappa$ for the partial sums $S_n$ of the perpetuity. At integer roots a shorter
argument covers every law. The mean of $\min(s^\kappa,s^{\kappa/2})$ does not increase when $s$ is multiplied by $A$, and it drops by a
fixed amount when $s>1$. This bounds all the sums that arise, without a renewal theorem.

For the detection theorem, the record is cut into long blocks separated by short strips. The
delicate step is to remove the strips. Bounding the probability that a burst starts in a strip is
not enough, because such bursts do occur. We instead bound the Hellinger distance
of a strip-only record from noise and pass the result through a common overwriting channel.

\subsection{Related work}

The tail of $X$ goes back to Kesten \cite{Kesten} and Goldie \cite{Goldie}; see also
\cite{BuraczewskiBook}. When $\mu=\infty$, Kevei \cite{Kevei} obtained tails with a slowly varying
correction under regular variation and renewal conditions; his theorem applies to $1+X$. We need only $\P(X>x)=o(x^{-\kappa})$ in that case,
which holds with no such assumption (Lemma~\ref{lem:tail}). Jakubowski and Szewczak
\cite{JakubowskiSzewczak} found the leading term of the truncated moment $\E[X^\kappa;X\le x]$, for arithmetic
laws too, when $\E[A^\kappa\min(\log^+A,x)]$ is regularly varying in $x$ with index in $[0,1)$. This gives the
linear part of Corollary~\ref{cor:renewal}(c), and of~(b) when $\mu<\infty$. Large deviations for the partial sums
of the recursion are studied in \cite{BuraczewskiLD}. A continuum version of the matrix problem
with an explicit exponent is solved in \cite{CometsGiacominGreenblatt}, and the leading-power
results are applied to dimers in \cite{MoulardToninelli}.

Limits that are Gaussian or infinitely divisible are classical for independent sparse mixtures
\cite{Ingster,DonohoJin,CaiWu,DitzhausJanssen}, within the general theory of statistical experiments
\cite{LeCam,JanssenMilbrodtStrasser}. Our data are dependent and the hidden chain has to be
integrated out. The closest precedent for the regular regime is Gassiat and K\'eribin
\cite{GassiatKeribin}, who study the same two-state model with known emissions; their covariance
formula contains the regular information constant (Remark~\ref{rem:GK}). Likelihood ratio tests at
other boundary points of hidden Markov models are treated in \cite{DannemannHolzmann}, and
\cite{BajovicEtAl} relates fixed-rate detection exponents to Lyapunov exponents.
Kasahara and Shimotsu \cite{KasaharaShimotsu} study tests for the number of regimes with transition
probabilities bounded away from zero (Assumption~2(a)). Here the entry probability tends to zero
while the emission laws remain fixed.

\subsection{Organization and conventions}

Section~\ref{sec:results} states the results. Sections~\ref{sec:tail} and~\ref{sec:proofmatrix} prove
Theorems~\ref{thm:matrix} and~\ref{thm:renewal}, and Section~\ref{sec:beta} checks it on a solvable family.
Sections~\ref{sec:blocks} and~\ref{sec:proofdetection} prove the detection theorem.
Section~\ref{sec:entropy} treats relative entropy. Section~\ref{sec:lean} describes the formal
verification, and Section~\ref{sec:open} lists open questions.

We write $m_p=\E A^p$. On $\{A=0\}$ we set $A^\kappa\log A=0$. The letter $K$ denotes a finite
constant that may change from line to line and does not depend on $t$, $\eps$ or $n$. Total variation
is $\TV(P,Q)=\sup_S|P(S)-Q(S)|$, and $H^2(P,Q)=\int(\sqrt{\di P}-\sqrt{\di Q})^2$, so that
$\TV\le H$ and $H^2$ is subadditive over products. The Le Cam distance between two experiments with
the same parameter set is at most $\delta$ if, in each direction, a Markov kernel not depending on
the parameter maps one family to within total variation $\delta$ of the other, uniformly in the
parameter.

\section{Results}\label{sec:results}

\subsection{The singular coefficient}

\begin{theorem}\label{thm:matrix}
Let $A\ge0$ be nonconstant with $\E A^\kappa=1$ for some $\kappa>0$. Suppose that the conditional law
of $\log A$ given $A>0$ is not supported on $c\Z$ for any $c>0$. Then $0<\Delta<\infty$ and
$0<\mu\le\infty$. Set $J=0$ if $\mu=\infty$. With $d=\lceil\kappa\rceil-1$ there is a polynomial
\[
P(t)=\sum_{j=1}^{d}(-1)^{j+1}\ell_j\,t^j,
\]
in which each $\ell_j>0$ is a rational function of $m_1,\dots,m_j$, such that as $t\downarrow0$
\begin{equation}\label{eq:main}
\lambda(t)-P(t)=
\begin{cases}
\Bigl(\dfrac{\pi J}{\sin(\pi\kappa)}+o(1)\Bigr)\,t^\kappa, & \kappa\notin\N,\\[2.2ex]
\bigl((-1)^{\kappa+1}J+o(1)\bigr)\,t^\kappa\log(1/t), & \kappa\in\N.
\end{cases}
\end{equation}
\end{theorem}

Thus the term of order $t^\kappa$, or $t^\kappa\log(1/t)$, is present exactly when $\mu<\infty$. When
$\mu=\infty$ the theorem says only that the remainder is of smaller order. At integer roots the next
scale is given by Theorem~\ref{thm:renewal}.

For integer $\kappa$ the difference defining $\Delta$ is a polynomial in $X$ of degree
$\kappa-1$, so only moments of order below $\kappa$ enter. At $\kappa=1$ we have $\Delta=1$
directly. At $\kappa=2$, $m_1<1$ and $\E X=m_1/(1-m_1)$, giving
$\Delta=1+2\E X=(1+m_1)/(1-m_1)$. When $\mu<\infty$ these identities yield
\begin{align}
\kappa=1:&\quad \lambda(t)=\frac{1+o(1)}{\E[A\log A]}\;t\log(1/t),\label{eq:k1}\\
\kappa=2:&\quad \lambda(t)=\frac{m_1}{1-m_1}\,t-
\Bigl(\frac{1+m_1}{1-m_1}\Bigr)^{2}\,\frac{1+o(1)}{2\,\E[A^2\log A]}\;t^2\log(1/t).\label{eq:k2}
\end{align}

\paragraph{Havret's conjecture.} Havret \cite[Conjecture~1.2]{Havret} writes the coupling as
$\eps=\sqrt t$. For nonnegative, nondeterministic $A$ with nonarithmetic logarithm and
$\E A^\kappa=1$, he conjectures that
\begin{equation}\label{eq:havret}
\lambda=\sum_{j=1}^{\lfloor\kappa\rfloor}(-1)^{j+1}\ell_j\eps^{2j}+(-1)^{\lceil\kappa\rceil+1}C_A\,\eps^{2\kappa}
+o(\eps^{2\kappa})\qquad(\kappa\notin\N),
\end{equation}
and, for $\kappa\in\N$, the same with the sum stopped at $\kappa-1$, singular term
$(-1)^{\kappa+1}C_A\,\eps^{2\kappa}\log(1/\eps)$ and error $o(\eps^{2\kappa}\log(1/\eps))$, for some constant $C_A>0$. A second part concerns
$\E\log A=0$.

\begin{corollary}\label{cor:havret}
Under the hypotheses of the first part of Havret's conjecture:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $\E[A^\kappa\log A]<\infty$, the expansion holds, with
\[
C_A=\frac{\pi J}{|\sin(\pi\kappa)|}\quad(\kappa\notin\N),\qquad C_A=2J\quad(\kappa\in\N);
\]
\item if $\E[A^\kappa\log A]=\infty$, no constant $C_A>0$ satisfies it. Such laws exist for every
$\kappa>0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part (a) is Theorem~\ref{thm:matrix} with $t=\eps^2$, since $\sin(\pi\kappa)$ has the sign
$(-1)^{\lceil\kappa\rceil+1}$ and $\log(1/t)=2\log(1/\eps)$. The coefficients $\ell_j$ agree because
an asymptotic expansion determines them. In part (b) the singular coefficient is zero. For an
example, let $V$ have density proportional to $v^{-1-\kappa}(\log v)^{-2}$ on $(e,\infty)$. Then
$1<\E V^\kappa<\infty$ and $\E[V^\kappa\log V]=\infty$. Let $A$ equal $V$
with probability $w=(1-2^{-\kappa})/(\E V^\kappa-2^{-\kappa})$ and $1/2$ otherwise. Then $\E A^\kappa=1$, the
law is nonarithmetic because $V$ has a density, and $\mu=\infty$.
\end{proof}

The second part of the conjecture, the balanced case $\E\log A=0$, is not covered by our theorem.

\subsection{The detection problem}

Let $(\sigma_i)$ be a stationary Markov chain on $\{0,1\}$ that moves from $0$ to $1$ with
probability $a=h\eps$ and stays in $1$ with probability $q\in(0,1)$. Given the chain, the observations
are independent, with law $f_{\sigma_i}$ on a standard Borel space. The laws $f_0\ne f_1$ and $q$ are
known, and $f_1\ll f_0$. We observe $n$ values and not the chain. The unknown parameter is
$h\in[0,\hb]$. Write $\E_0$ for expectation under $h=0$, when the data are iid with law $f_0$, and put
\begin{equation}\label{eq:detnotation}
r=\frac{\di f_1}{\di f_0},\qquad A=q\,r,\qquad c=\frac{1-q}{q},\qquad Z=cX,
\end{equation}
with $X$ as in \eqref{eq:perp} for iid copies of $A$ under $f_0$. Since $\E_0A=q$, we have $\E_0Z=1$.
In fact $Z$ has the law of the likelihood ratio of a single burst that starts at a given site
(Section~\ref{sec:blocks}). We distinguish three regimes, each with its own scale $\rho$:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Regime & Assumption & Scale $\rho(\eps)$\\
\midrule
Heavy & \eqref{eq:root} holds with $1<\kappa<2$; $\mu<\infty$; $\log A$ nonarithmetic & $\eps^\kappa$\\
Critical & the same with $\kappa=2$ & $\eps^2\log(1/\eps)$\\
Regular & $\E_0A^2<1$ & $\eps^2$\\
\bottomrule
\end{tabular}
\end{center}
Here nonarithmetic refers to the law of $\log A$ given $A>0$, as in Theorem~\ref{thm:matrix}. The variance
of $Z$ is finite in the regular regime. In the other two it is infinite, since $\P_0(Z>x)$ is of exact order
$x^{-\kappa}$ by Lemma~\ref{lem:tail}.

\begin{theorem}\label{thm:detection}
Let $n=n(\eps)$ satisfy $n\rho(\eps)\to\tau\in(0,\infty)$ as $\eps\downarrow0$. For every
$\hb<\infty$ the experiment of $n$ observations with parameter $h\in[0,\hb]$ converges in Le Cam
distance to the following limit.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\emph{Heavy regime.} One observes a Poisson random measure on $(0,\infty)$ with intensity
$(1+hx)\,\nu(\di x)$, where
\begin{equation}\label{eq:nu}
\nu(\di x)=\tau\,c^\kappa\,\kappa J\,x^{-1-\kappa}\dd x .
\end{equation}
\item\emph{Critical and regular regimes.} One observes a normal variable with mean $h\sqrt{\tau I}$
and variance $1$, where
\begin{equation}\label{eq:info}
I_{\mathrm{crit}}=2c^2J=\frac{(1+q)^2}{q^2\,\E_0[A^2\log A]},\qquad
I_{\mathrm{reg}}=\Var_0(Z)\,\frac{1+q}{1-q}=\frac{\E_0r^2-1}{1-\E_0A^2}\cdot\frac{1+q}{1-q}.
\end{equation}
\end{enumerate}
\end{theorem}

For each $h\in[0,\hb]$, the intensity $\Lambda_h(\di x)=(1+hx)\nu(\di x)$ has no mass on $(-\infty,0]$
and is finite on $(s,\infty)$ for every $s>0$. The limiting Poisson law $Q_h$ is a probability law
on measures on $\R$ whose realizations $m$ have these same two properties almost surely. In the
formal characterization, for every bounded, nonnegative measurable function $g:\R\to\R$ that vanishes
on $(-\infty,s]$ for some $s>0$,
\[
\mathbb E_{Q_h}\exp\left(-\int g\,\di m\right)
=\exp\left(\int(e^{-g}-1)\,\di\Lambda_h\right).
\]
The boundedness and finite upper tails ensure the displayed integrals are finite. For every intensity with the
stated support and upper-tail conditions, the characterization determines the probability law uniquely
on the space of measures with its evaluation sigma algebra. These intensity and test-class conditions
are explicit in the corrected Lean statement.

The intensity $\nu$ has infinite mass near $0$, so the Poisson limit is not an experiment of finitely
many visible bursts. Let $\Pi$ be the Poisson measure with intensity $\nu$, which is the case $h=0$. The likelihood ratio of $h$ against $0$ in
the limit is
\begin{equation}\label{eq:poissonL}
\log L_h=\int\log(1+hx)\,(\Pi-\nu)(\di x)+\int\bigl[\log(1+hx)-hx\bigr]\nu(\di x).
\end{equation}

For $0<h_-\le h_+$, let $\mathcal R_n(h_-,h_+)$ be the infimum over all randomized tests of the
probability of a false alarm at $h=0$ plus the largest probability of a miss over $h\in[h_-,h_+]$.

\begin{corollary}\label{cor:risk}
If $n\rho(\eps)\to\tau\in(0,\infty)$, then
\[
\mathcal R_n(h_-,h_+)\longrightarrow
\begin{cases}
\E_0\min(1,L_{h_-}) & \text{in the heavy regime},\\
2\Phi\bigl(-\tfrac12h_-\sqrt{\tau I}\bigr) & \text{in the critical and regular regimes}.
\end{cases}
\]
If $n\rho(\eps)\to0$, then $\mathcal R_n(h_-,h_+)\to1$. If $n\rho(\eps)\to\infty$, then
$\mathcal R_n(h_-,h_+)\to0$.
\end{corollary}

The limit depends only on $h_-$, so not knowing $h$ within the bracket costs nothing to first order.

\begin{example}[Gaussian emissions]\label{ex:gauss}
Let $f_0=N(0,1)$ and $f_1=N(\theta,1)$ with $\theta>0$. Then $\E_0r^s=e^{\theta^2s(s-1)/2}$, and
$\E_0A^\kappa=1$ has the solution
\begin{equation}\label{eq:gausskappa}
\kappa=1+\frac{2\log(1/q)}{\theta^2},\qquad \E_0[A^\kappa\log A]=\tfrac12\kappa\theta^2 .
\end{equation}
The regimes are separated by the signal strength $\theta_c^2=2\log(1/q)$. For $\theta<\theta_c$ one
needs $n\asymp\eps^{-2}$ observations and
\[
I_{\mathrm{reg}}=\frac{(e^{\theta^2}-1)(1+q)}{(1-q)(1-q^2e^{\theta^2})}.
\]
This diverges as $\theta\uparrow\theta_c$. At $\theta=\theta_c$ the scale gains a logarithm, and
\[
I_{\mathrm{crit}}=\frac{(1+q)^2}{2q^2\log(1/q)} .
\]
For $\theta>\theta_c$ one needs only $n\asymp\eps^{-\kappa}$ observations. The exponent falls from $2$
towards $1$ as the signal grows (Figure~\ref{fig:one}, right). Longer bursts help in the same way,
since $\theta_c\to0$ as $q\uparrow1$.
\end{example}

\begin{remark}\label{rem:GK}
The regular information is not new. Gassiat and K\'eribin \cite{GassiatKeribin} parametrize the same
model by the stationary mass $u$ of the rare state and the exit probability $s=1-q$, so that
$a=su/(1-u)$. Their covariance (6) on the diagonal, multiplied by $N^2=\E_0(r-1)^2$, is the
information for $u$. Division by $s^2$ converts it to the information for $a$:
\[
\frac{N^2(1-q^2)}{(1-q)^2\,[1-q^2(1+N^2)]}=I_{\mathrm{reg}} .
\]
Their theorem concerns the null law of a likelihood ratio statistic, under further moment and support
conditions on $r$. Theorem~\ref{thm:detection} adds
the convergence of the full local experiment, and the critical and heavy regimes.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.5\textwidth,height=0.4\textwidth,xmode=log,
 xlabel={$t$},ylabel={$(\lambda(t)-P(t))\big/\bigl(\tfrac{\pi J}{\sin\pi\kappa}t^\kappa\bigr)$},
 ymin=0.3,ymax=1.05,xmin=1e-7,xmax=0.4,
 legend pos=south west,legend style={font=\footnotesize,draw=none,fill=none},
 legend cell align=left,tick label style={font=\footnotesize},label style={font=\small},
 axis lines=left]
\addplot[densely dotted,domain=1e-7:0.4,forget plot]{1};
\addplot[thick,black] coordinates {(1.0e-7,0.999841) (3.162e-7,0.999718) (1.0e-6,0.999499) (3.162e-6,0.999109) (1.0e-5,0.998417) (3.162e-5,0.99719) (0.0001,0.995018) (0.0003162,0.991185) (0.001,0.984467) (0.003162,0.972814) (0.01,0.95297) (0.03162,0.920192) (0.1,0.868616) (0.3162,0.793113)};
\addlegendentry{$\kappa=\frac12$, $b=\frac23$}
\addplot[thick,blue!70!black,dashed] coordinates {(1.0e-7,0.999325) (3.162e-7,0.9988) (1.0e-6,0.997868) (3.162e-6,0.996215) (1.0e-5,0.993285) (3.162e-5,0.98811) (0.0001,0.979016) (0.0003162,0.963183) (0.001,0.936053) (0.003162,0.890842) (0.01,0.818972) (0.03162,0.713189) (0.1,0.57479) (0.3162,0.42082)};
\addlegendentry{$\kappa=\frac52$, $b=\frac23$}
\addplot[thick,red!75!black,dashdotted] coordinates {(1.0e-7,0.999011) (3.162e-7,0.998243) (1.0e-6,0.996879) (3.162e-6,0.994464) (1.0e-5,0.990197) (3.162e-5,0.982696) (0.0001,0.969629) (0.0003162,0.947215) (0.001,0.909764) (0.003162,0.849869) (0.01,0.760479) (0.03162,0.639993) (0.1,0.498221) (0.3162,0.356015)};
\addlegendentry{$\kappa=\frac32$, $b=\frac54$}
\end{axis}
\end{tikzpicture}\hfill
\begin{tikzpicture}
\begin{axis}[width=0.46\textwidth,height=0.4\textwidth,
 xlabel={$\theta^2/(2\log(1/q))$},ylabel={sample-size exponent},
 xmin=0,xmax=5,ymin=0.9,ymax=2.15,tick label style={font=\footnotesize},label style={font=\small},
 axis lines=left,clip=false]
\addplot[thick,black,domain=0:1]{2};
\addplot[thick,black,domain=1:5,samples=80]{1+1/x};
\addplot[densely dotted,domain=0:5]{1};
\addplot[only marks,mark=*,mark size=1.6pt] coordinates {(1,2)};
\node[font=\footnotesize,anchor=south west] at (axis cs:1.05,1.97) {critical: $n\asymp\eps^{-2}/\log(1/\eps)$};
\node[font=\footnotesize,anchor=north] at (axis cs:0.55,1.95) {regular};
\node[font=\footnotesize,anchor=south west] at (axis cs:2.4,1.44) {heavy: $n\asymp\eps^{-\kappa}$};
\end{axis}
\end{tikzpicture}
\caption{Left: the singular part of $\lambda(t)$ divided by its predicted leading term, for the
solvable family of Section~\ref{sec:beta}, computed from the exact formula \eqref{eq:hyper}. Right:
the exponent $\lim_{\eps\downarrow0}\log n/\log(1/\eps)$ of the sample size needed for detection, for
Gaussian emissions (Example~\ref{ex:gauss}). At the marked transition the exponent is $2$ and a factor
$\log(1/\eps)$ is saved.}
\label{fig:one}
\end{figure}

\subsection{Relative entropy}

Let $P_a^{(n)}$ be the law of $n$ observations with entry probability $a$. In particular
$P_0^{(n)}=f_0^{\otimes n}$.

\begin{theorem}\label{thm:entropy}
In each regime of Theorem~\ref{thm:detection} the limit
$e(a)=\lim_{n\to\infty}n^{-1}\KL(P_0^{(n)}\,\|\,P_a^{(n)})$ exists for small $a$, and
$\KL(P_0^{(n)}\,\|\,P_a^{(n)})=n\,e(a)+O(a)$ uniformly in $n\ge1$. As $a\downarrow0$,
\begin{equation}\label{eq:entropy}
e(a)\sim
\begin{cases}
\dfrac{\pi\,c^\kappa J}{|\sin(\pi\kappa)|}\,a^\kappa & \text{heavy},\\[1.6ex]
c^2J\,a^2\log(1/a)=\tfrac12I_{\mathrm{crit}}\,a^2\log(1/a) & \text{critical},\\[0.6ex]
\tfrac12I_{\mathrm{reg}}\,a^2 & \text{regular}.
\end{cases}
\end{equation}
\end{theorem}

These are the reverse relative entropies of the limit experiments of Theorem~\ref{thm:detection}
(Section~\ref{sec:agreement}). Weak convergence alone would not give this, because the log likelihoods
are unbounded.

\subsection{Integer roots of arbitrary laws}

Let $Q_0=1$ and $Q_n=\prod_{l=1}^nA_l$.

\begin{theorem}\label{thm:renewal}
Let $A\ge0$ be nonconstant with $\E A^\kappa=1$ for an integer $\kappa\ge1$. The law of $\log A$ may be
arithmetic and $\mu$ may be infinite. Put
\begin{equation}\label{eq:U}
U(L)=\sum_{n\ge0}\E\bigl[Q_n^\kappa;\,Q_n\le e^L\bigr].
\end{equation}
Then $U(L)$ is finite and tends to infinity as $L\to\infty$. With $P$ as in Theorem~\ref{thm:matrix},
as $t\downarrow0$,
\begin{equation}\label{eq:renewal}
\lambda(t)=P(t)+(-1)^{\kappa+1}\,\frac{\Delta^2}{\kappa}\,t^\kappa\,U\bigl(\log(1/t)\bigr)+O(t^\kappa).
\end{equation}
\end{theorem}

If each multiplier is weighted by $A^\kappa$, then $\log Q_n$ is a random walk whose steps have mean
$\mu\in(0,\infty]$, and $U(L)$ is its expected number of visits to $(-\infty,L]$, time zero included. So
$U(L)$ grows like $L/\mu$ when $\mu$ is finite, and more slowly than $L$ when $\mu=\infty$.

\begin{corollary}\label{cor:renewal}
Under the hypotheses of Theorem~\ref{thm:renewal}, as $t\downarrow0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(-1)^{\kappa+1}t^{-\kappa}\bigl(\lambda(t)-P(t)\bigr)\to\infty$;
\item $\lambda(t)-P(t)=\bigl((-1)^{\kappa+1}J+o(1)\bigr)t^\kappa\log(1/t)$, with $J=0$ if $\mu=\infty$;
\item for the law constructed in the proof of Corollary~\ref{cor:havret}(b),
\[
\lambda(t)-P(t)\sim(-1)^{\kappa+1}\,\frac{\Delta^2}{\kappa\,w\,\E V^\kappa}\;\frac{t^\kappa\log(1/t)}{\log\log(1/t)} .
\]
\end{enumerate}
\end{corollary}

Part (a) is due to Havret \cite[Theorem~A(2)]{Havret} for $A>0$, with a different proof. Part (b) extends the
integer case of Theorem~\ref{thm:matrix} to arithmetic laws. Log-periodic oscillations can then appear only
at order $t^\kappa$, below the leading term. Part (c) shows by how much Havret's prediction fails for that law.

\section{The tail of the perpetuity}\label{sec:tail}

In this section and in Section~\ref{sec:proofmatrix}, except Section~\ref{sec:arbitrary}, the hypotheses of
Theorem~\ref{thm:matrix} hold. We first collect elementary facts.

Since $x\mapsto x^{p/\kappa}$ is strictly concave and $A^\kappa$ is nonconstant with mean $1$, we have
$m_p<1$ for $0<p<\kappa$. The products $Q_i=\prod_{l\le i}A_l$ satisfy $\E Q_i^p=m_p^i$. Summing with
the triangle inequality in $L^p$ if $p\ge1$, or with subadditivity of $x^p$ if $p<1$, gives
\begin{equation}\label{eq:Xmoments}
\E X^p<\infty\qquad(0<p<\kappa).
\end{equation}
For $0<\delta<\kappa$, convexity of $s\mapsto a^s$ gives
$a^\kappa\log a\ge(a^\kappa-a^{\kappa-\delta})/\delta$. Hence $\mu\ge(1-m_{\kappa-\delta})/\delta>0$,
while the negative part of $A^\kappa\log A$ is bounded; so $0<\mu\le\infty$. Finally,
$0<(1+x)^\kappa-x^\kappa\le1$ if $\kappa\le1$, and this difference is at most
$\kappa(1+x)^{\kappa-1}$ if $\kappa>1$. By \eqref{eq:Xmoments}, $0<\Delta<\infty$.

\begin{lemma}\label{lem:tail}
As $x\to\infty$, $x^\kappa\,\P(X>x)\to C:=\Delta/(\kappa\mu)$, with $C=0$ if $\mu=\infty$. Moreover
$\P(X>x)\le Kx^{-\kappa}$ for all $x>0$.
\end{lemma}

For $\mu<\infty$ this is the theorem of Kesten and Goldie. We give a short proof that includes
$\mu=\infty$, since we use the lemma in that case with no regularity of the tail of $A$.

\begin{proof}
\emph{Step 1: a random walk.} Let $F$ be the law of $\xi=\log A$ after weighting by $A^\kappa$; it is a
probability measure on $\R$. Let $W_n$ be the random walk with step law $F$ and $W_0=0$, and let
$U=\sum_{n\ge0}F^{*n}$ be its potential measure. For $0<\delta<\kappa$ we have
$\E_Fe^{-\delta\xi}=m_{\kappa-\delta}<1$, so
\begin{equation}\label{eq:walkbound}
\P_F(W_n\le y)\le e^{\delta y}m_{\kappa-\delta}^{\,n}.
\end{equation}
Therefore $W_n\to\infty$ almost surely. After the first visit to an interval $[x,x+1]$, a later visit
requires an increment of at most $1$, so by \eqref{eq:walkbound}
$U([x,x+1])\le e^\delta/(1-m_{\kappa-\delta})$ for every $x$.

\emph{Step 2: limits are multiples of Lebesgue measure.} Put $U_x(\cdot)=U(x+\cdot)$. By Step~1 every
sequence $x\to\infty$ has a subsequence along which $U_x$ converges vaguely to some $V$ with
uniformly bounded mass on unit intervals. Passing to the limit in $U=\delta_0+F*U$ gives $V=F*V$. Let
$k$ be continuous with compact support and $u(z)=\int k(y-z)\,V(\di y)$. Then $u$ is bounded and
continuous, and $u(z)=\E_Fu(z-\xi)$. So $u(z-W_n)$ is a bounded martingale. Its limit is invariant
under finite permutations of the steps, hence constant by the Hewitt--Savage law, and equal to its
mean $u(z)$. Conditioning on the first step gives $u(z-\xi)=u(z)$ almost surely. By continuity
$u(z-s)=u(z)$ for every $s$ in the support of $F$. This support generates a dense subgroup of $\R$ by
the nonarithmetic hypothesis, so $u$ is constant. As $k$ was arbitrary, $V=c_0\dd y$ for some
$c_0\ge0$.

\emph{Step 3: the constant.} Fix $x>0$. The number of upward minus downward crossings of $x$ by
$W_0,\dots,W_{N+1}$ is $\one\{W_{N+1}>x\}$. Taking expectations and letting $N\to\infty$,
\begin{equation}\label{eq:flux}
\int_{(-\infty,0]}\P_F(\xi>-y)\,U_x(\di y)-\int_{(0,\infty)}\P_F(\xi\le-y)\,U_x(\di y)=1 .
\end{equation}
In the second integral $\P_F(\xi\le-y)\le e^{-\delta y}$, so its tail is negligible uniformly in $x$.
On compact intervals both integrals converge along the subsequence, because the integrands are
monotone and have at most countably many discontinuities. If $\mu=\E_F\xi<\infty$, the tail of the
first integral is also uniformly negligible, since $y\mapsto\P_F(\xi>y)$ is monotone and integrable.
Then \eqref{eq:flux} becomes $c_0(\E_F\xi^+-\E_F\xi^-)=1$, that is $c_0=1/\mu$. If $\mu=\infty$, then
$c_0\int_0^L\P_F(\xi>y)\dd y$ is bounded uniformly in $L$ by \eqref{eq:flux}, which forces $c_0=0$. The limit does not
depend on the subsequence, so $U_x\to\mu^{-1}\dd y$ vaguely, with $1/\infty=0$.

\emph{Step 4: from the walk to $X$.} Let $X_1=1+X$. Then $X_1-1$ has the law of $AX_1'$ with $X_1'$ an
independent copy of $X_1$. Put
\[
f(z)=e^{\kappa z}\,\P(X_1>e^z),\qquad \psi(z)=e^{\kappa z}\,\P(X_1-1\le e^z<X_1).
\]
Then $f=\psi+F*f$. Iterating $n$ times leaves the remainder $e^{\kappa z}\P(Q_nX_1'>e^z)$, with $X_1'$
independent of $Q_n$. This is at most $e^{(\kappa-p)z}m_p^n\,\E X_1^p$ for $p<\kappa$ and tends to $0$.
So $f=U*\psi$. By Tonelli, $\int\psi=\E[X_1^\kappa-(X_1-1)^\kappa]/\kappa=\Delta/\kappa$. For $b>0$,
\[
\int_z^{z+b}f(s)\dd s=\int\psi(w)\,U([z-w,z+b-w])\dd w\longrightarrow\frac{b}{\mu}\cdot\frac{\Delta}{\kappa}=bC
\]
by dominated convergence, and likewise over $[z-b,z]$. Because $z\mapsto\P(X_1>e^z)$ is nonincreasing,
\[
\frac{e^{-\kappa b}}b\int_z^{z+b}f(s)\dd s\le f(z)\le\frac{e^{\kappa b}}b\int_{z-b}^zf(s)\dd s .
\]
Let $z\to\infty$ and then $b\downarrow0$ to get $f(z)\to C$. Replacing $X_1$ by $X_1-1$ does not
change the limit. The uniform bound follows, since $x^\kappa\P(X>x)\le x_0^\kappa$ for $x\le x_0$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:matrix} and~\ref{thm:renewal}}\label{sec:proofmatrix}

\subsection{A stationary recursion}

Let $v=(v_1,v_2)^{\mathsf T}$ have nonnegative entries with $v_1>0$, and put $y=\sqrt t\,v_2/v_1$.
Multiplication by $M_t(A)$ multiplies $v_1$ by $1+y$ and changes $y$ to
\begin{equation}\label{eq:F}
F_t(y)=F_t(y;A)=\frac{A(t+y)}{1+y}.
\end{equation}
For $0<t<1$ the map $F_t$ is nondecreasing on $[0,\infty)$, has Lipschitz constant at most $A$, and
satisfies $F_t(y)\le A(t+y)$ and $F_t(y)\le A$. Extend the multipliers to a two-sided iid sequence.
Iterating from $0$ in the distant past gives an increasing sequence bounded by the corresponding
affine iteration, so it converges to a stationary solution $Y_t$ with
\begin{equation}\label{eq:domination}
0\le Y_t\le tX,
\end{equation}
where $X$ is the perpetuity of the same past.

\begin{lemma}\label{lem:lyap}
$\lambda(t)=\E\log(1+Y_t)$.
\end{lemma}

\begin{proof}
Start the product at $v=(1,1)^{\mathsf T}$, so that $y_0=\sqrt t$, and compare with the stationary
trajectory driven by the same multipliers. The difference after $n$ steps is at most
$Q_n|y_0-Y_t^{(0)}|$, where $Y_t^{(0)}$ is the stationary value at time $0$. By Markov's inequality and
$\E Q_n^p=m_p^n$, the $Q_n$ are almost surely summable. Since $y\mapsto\log(1+y)$ is $1$-Lipschitz, the
sums of $\log(1+y_k)$ along the two trajectories differ by a bounded amount. By \eqref{eq:Xmoments} and
\eqref{eq:domination}, $\log(1+Y_t)$ is integrable, and the ergodic theorem gives
$n^{-1}\log v_1^{(n)}\to\E\log(1+Y_t)$. The sum of the entries of $v^{(n)}$ is
$v_1^{(n)}(1+y_n/\sqrt t)$ with $y_n\le A_n$, and $n^{-1}\log(1+A_n/\sqrt t)\to0$ because
$\E\log(1+A)<\infty$. For nonnegative matrices this sum is comparable to the norm of the product.
\end{proof}

\begin{lemma}\label{lem:coupling}
If $\kappa/2<p<\kappa$, then $\E|tX-Y_t|^p\le Kt^\kappa$ for $0<t<1$.
\end{lemma}

\begin{proof}
Let $u=tX$ and $D=u-Y_t\ge0$ at one time, and let $D'$ be the value one step later, with fresh
multiplier $A$. Then
\[
D'=\bigl[A(t+u)-F_t(u)\bigr]+\bigl[F_t(u)-F_t(Y_t)\bigr]\le A\,(t+u)\min(u,1)+A\,D .
\]
The first term has $p$-th moment at most $Kt^\kappa$. Indeed $(t+u)^p\min(u,1)^p$ is at most
$Kt^{2p}$ for $u\le t$, at most $Ku^{2p}$ for $t<u\le1$, and at most $Ku^p$ for $u>1$. By
Lemma~\ref{lem:tail}, $\P(u>s)\le Kt^\kappa s^{-\kappa}$. Integrating, and using $p<\kappa<2p$, each
contribution is $O(t^\kappa)$. Since $D$ and $D'$ have the same law, finite $p$-th moment and
$\E A^p=m_p<1$, Minkowski's inequality ($p\ge1$) or subadditivity ($p<1$) gives the claim.
\end{proof}

\subsection{Removing the regular powers}

If $\kappa>1$, the powers $t,\dots,t^d$ in $\E\log(1+Y_t)$ hide the singular term. To remove them we add
$\E\varphi(F_t(y))-\varphi(y)$ to $\log(1+y)$, for a polynomial $\varphi$. By stationarity this does not change
the mean at $y=Y_t$.

Seek a polynomial $\varphi_t(y)=\sum_{j=1}^{d}\varphi_j(t)y^j$ such that, with
$B(t)=\E\varphi_t(tA)$, the function
\begin{equation}\label{eq:residual}
R_t(y)=\log(1+y)+\E\varphi_t(F_t(y))-\varphi_t(y)-B(t)
\end{equation}
vanishes to order $d+1$ at $y=0$. Here the expectation is over a fresh $A$. If $d=0$ then
$\varphi_t=0$. Since $R_t(0)=0$, the conditions are
\begin{equation}\label{eq:system}
\varphi_i=\frac{(-1)^{i+1}}i+\sum_{j=1}^{d}m_j\varphi_j\,[y^i]\Bigl(\frac{t+y}{1+y}\Bigr)^{j}
\qquad(1\le i\le d).
\end{equation}
At $t=0$ the coefficient $[y^i](y/(1+y))^j$ vanishes for $j>i$ and equals $1$ for $j=i$. The system is
then triangular with diagonal entries $1-m_i\ne0$. So \eqref{eq:system} has a unique solution, analytic
in $t$ near $0$. By stationarity of $Y_t$ and Lemma~\ref{lem:lyap},
\begin{equation}\label{eq:cobound}
\lambda(t)=B(t)+\E R_t(Y_t).
\end{equation}
All moments used are finite because $d<\kappa$. Define $P$ as the Taylor polynomial of $B$ of
degree $d$ at $0$.

\begin{lemma}\label{lem:signs}
$P(t)=\sum_{j=1}^d(-1)^{j+1}\ell_jt^j$, where $\ell_j>0$ is a rational function of $m_1,\dots,m_j$.
\end{lemma}

\begin{proof}
Put $g_i(s)=(-1)^{i+1}\varphi_i(-s)$. Substituting $t=-s$ and $y=-u$ in \eqref{eq:system} gives
\begin{equation}\label{eq:positive}
g_i(s)=\frac1i+\sum_{j=1}^dm_j\,g_j(s)\,[u^i]\Bigl(\frac{s+u}{1-u}\Bigr)^{j}.
\end{equation}
The matrix of this system has power series entries in $s$ with nonnegative coefficients. At $s=0$ it is
triangular with diagonal $m_i<1$, so its spectral radius is less than $1$ and the Neumann series
converges for small $s$. Hence each $g_i$ has nonnegative Taylor coefficients and $g_i(0)\ge1/i$.
Moreover $B(-s)=\sum_jm_j\varphi_j(-s)(-s)^j=-\sum_jm_jg_j(s)s^j$. Comparing coefficients of $s^r$,
\begin{equation}\label{eq:ell}
\ell_r=\sum_{j=1}^rm_j\,[s^{r-j}]g_j\ \ge\ m_r\,g_r(0)>0 .
\end{equation}
It remains to see which moments enter. The coefficient $[s^l u^i]\bigl((s+u)/(1-u)\bigr)^j$ vanishes
unless $l\ge j-i$. By \eqref{eq:positive}, $[s^k]g_i$ therefore depends only on coefficients
$[s^{k-l}]g_j$ with $j+(k-l)\le i+k$. So the coefficients $[s^k]g_i$ with $i+k\le r$ form a closed
system, which involves only $m_1,\dots,m_r$. It is solved recursively in $k$, and for fixed $k$ in $i$,
with divisions by $1-m_i$ only. By \eqref{eq:ell}, $\ell_r$ is a rational function of
$m_1,\dots,m_r$.
\end{proof}

\begin{lemma}\label{lem:residual}
There are $t_0>0$ and $K$ such that for $0\le t\le t_0$
\begin{equation}\label{eq:Rbound}
|R_t(y)|\le Ky^{d+1}\quad(0\le y\le1),\qquad |R_t(y)|\le K\bigl(1+y^d+\log(1+y)\bigr)\quad(y>1).
\end{equation}
Moreover $R_t\to R_0$ uniformly on compact subsets of $[0,\infty)$, and
\begin{equation}\label{eq:phi0}
\varphi_j(0)=\frac{(-1)^{j+1}}j\,\E(1+X)^j\qquad(1\le j\le d).
\end{equation}
\end{lemma}

\begin{proof}
The function $R_t$ is $\log(1+y)$ plus a combination of the functions $((t+y)/(1+y))^j$, $y^j$ and
constants, with coefficients bounded for small $t$. Its derivatives of order $d+1$ are bounded on
$[0,1]$, uniformly in $t$, so the first bound is Taylor's theorem. For $y>1$ use $(t+y)/(1+y)\le1$.
Uniform convergence follows from continuity of the $\varphi_j$.

For \eqref{eq:phi0}, note that $m_j\E(1+X)^j=\E X^j$, because $X$ has the law of $A(1+X')$. At $t=0$ we
have $[y^i](y/(1+y))^j=(-1)^{i-j}\binom{i-1}{j-1}$. Inserting \eqref{eq:phi0} in the right side of
\eqref{eq:system} and using $\binom{i-1}{j-1}/j=\binom ij/i$ gives
\[
\frac{(-1)^{i+1}}i\Bigl[1+\sum_{j=1}^i\binom ij\E X^j\Bigr]=\frac{(-1)^{i+1}}i\,\E(1+X)^i,
\]
so \eqref{eq:phi0} solves the system.
\end{proof}

We also use the following consequences of \eqref{eq:domination} and Lemma~\ref{lem:tail}, valid for
$0<\delta\le1\le M$ and $0<p<\kappa<p'$:
\begin{equation}\label{eq:truncated}
\E\bigl[\min(tX,\delta)^{p'}\bigr]\le Kt^\kappa\delta^{p'-\kappa},\qquad
\E\bigl[(tX)^p;\,tX>M\bigr]\le Kt^\kappa M^{p-\kappa}.
\end{equation}
The same bounds hold for any variable dominated by $tX$ or by a variable with the same law.

\subsection{Integer roots}

Let $\kappa\in\N$, so $d=\kappa-1$. By \eqref{eq:residual}, \eqref{eq:phi0} and the same binomial
identity, the first coefficient that is not cancelled is
\[
[y^\kappa]R_0=\frac{(-1)^{\kappa+1}}\kappa\Bigl[1+\sum_{j=1}^{\kappa-1}\binom\kappa j\E X^j\Bigr]
=\frac{(-1)^{\kappa+1}}\kappa\,\E\bigl[(1+X)^\kappa-X^\kappa\bigr]=\frac{(-1)^{\kappa+1}\Delta}{\kappa}.
\]
By \eqref{eq:Rbound} and \eqref{eq:truncated}, the event
$Y_t>1$ and the Taylor remainder of order $\kappa+1$ on $Y_t\le1$ each contribute $O(t^\kappa)$ to
$\E R_t(Y_t)$. The coefficient of $y^\kappa$ in $R_t$ tends to that in $R_0$. Hence
\begin{equation}\label{eq:intstep}
\E R_t(Y_t)=\Bigl(\frac{(-1)^{\kappa+1}\Delta}\kappa+o(1)\Bigr)\E\min(Y_t,1)^\kappa+O(t^\kappa).
\end{equation}

By Lemma~\ref{lem:tail},
\[
\E\min(tX,1)^\kappa=\int_0^1\kappa s^{\kappa-1}\P(tX>s)\dd s
=\kappa t^\kappa\int_0^{1/t}x^{\kappa-1}\P(X>x)\dd x=(\kappa C+o(1))\,t^\kappa\log(1/t).
\]
This is an upper bound for $\E\min(Y_t,1)^\kappa$. For the lower bound fix $\zeta>0$ and $p$ as in
Lemma~\ref{lem:coupling}. Then
\[
\P(Y_t>s)\ge\P\bigl(tX>(1+\zeta)s\bigr)-\P(tX-Y_t>\zeta s)\ge\P\bigl(tX>(1+\zeta)s\bigr)-Kt^\kappa(\zeta s)^{-p}.
\]
Multiply by $\kappa s^{\kappa-1}$ and integrate over $(0,1)$. The last term contributes
$O_\zeta(t^\kappa)$ because $p<\kappa$. Letting $t\downarrow0$ and then $\zeta\downarrow0$ gives
$\E\min(Y_t,1)^\kappa=(\kappa C+o(1))t^\kappa\log(1/t)$. Since $B(t)-P(t)=O(t^{\kappa})$,
\eqref{eq:cobound} and \eqref{eq:intstep} give
\[
\lambda(t)-P(t)=\bigl((-1)^{\kappa+1}\Delta C+o(1)\bigr)t^\kappa\log(1/t),
\]
and $\Delta C=\Delta^2/(\kappa\mu)=J$. This includes $\mu=\infty$, where $C=0$.

\subsection{Noninteger roots: reduction to finitely many steps}

Let $d<\kappa<d+1$. Write $F_t^{[n]}$ for the composition of $n$ maps \eqref{eq:F} with fresh
independent multipliers, and $\eta(\di y)=\kappa y^{-1-\kappa}\dd y$ on $(0,\infty)$.

\begin{proposition}\label{prop:finite}
The integrals $\mathcal I_n=\int_0^\infty\E R_0\bigl(F_0^{[n]}(y)\bigr)\,\eta(\di y)$ converge absolutely, their absolute integrals
$\int_0^\infty\bigl|\E R_0(F_0^{[n]}(y))\bigr|\,\eta(\di y)$ are bounded uniformly in $n$, and
\begin{equation}\label{eq:finite}
\lim_{t\downarrow0}t^{-\kappa}\,\E R_t(Y_t)=\lim_{n\to\infty}C\,\mathcal I_n ,
\end{equation}
where both limits exist.
\end{proposition}

\begin{proof}
\emph{Step 1: test functions.} Let $g$ be Lipschitz with compact support in $[\delta,\infty)$,
$\delta>0$, and let $\kappa/2<p<\kappa$. We claim that
\begin{equation}\label{eq:testclaim}
\limsup_{t\downarrow0}\Bigl|t^{-\kappa}\E g(Y_t)-C\int_0^\infty\E g\bigl(F_0^{[n]}(y)\bigr)\eta(\di y)\Bigr|
\le K_g\,m_p^{\,n/\max(1,p)} .
\end{equation}
By stationarity $\E g(Y_t)=\E g(F_t^{[n]}(Y_t))$ with multipliers independent of the pair $(Y_t,X)$.
Replace $Y_t$ by $tX$. By the Lipschitz property of $F_t$ and Lemma~\ref{lem:coupling}, the two
values after $n$ steps differ by a variable whose $p$-th moment is at most $Km_p^nt^\kappa$. Both are
dominated by the $n$-step affine iteration from $tX$, which again has the law of $tX$. If $p\le1$, use
$|g(x)-g(y)|\le K_g|x-y|^p$. If $p>1$, the difference $g(x)-g(y)$ vanishes unless the dominating
variable exceeds $\delta$, an event of probability at most $K_gt^\kappa$, and H\"older's inequality
applies. In both cases the error is at most $K_gm_p^{n/\max(1,p)}t^\kappa$.

Now fix $n$ and condition on the $n$ multipliers, with product $Q_n$. The affine bound reads
$F_t^{[n]}(y)\le tD_n+Q_ny$, where $D_n$ is a finite sum of products of distinct multipliers. If
$Q_n=0$, then $g(F_t^{[n]}(tX))=0$ for small $t$, and also $F_0^{[n]}\equiv0$. If $Q_n>0$, then for
small $t$ the variable $g(F_t^{[n]}(tX))$ vanishes unless $tX\ge\delta/(2Q_n)$. By
Lemma~\ref{lem:tail} the measures $t^{-\kappa}\P(tX\in\di y)$ converge weakly on each
$[y_0,\infty)$, $y_0>0$, to $C\eta$, with convergence of the total mass. Since $F_t^{[n]}\to F_0^{[n]}$
uniformly on compact sets, the conditional expectations of $t^{-\kappa}g(F_t^{[n]}(tX))$ converge to
$C\int g(F_0^{[n]}(y))\eta(\di y)$. They are bounded by $K_g\delta^{-\kappa}(D_n^\kappa+Q_n^\kappa)$,
which is integrable. Taking expectations proves \eqref{eq:testclaim}.

\emph{Step 2: the residual.} Let $\chi$ be a Lipschitz cutoff that is $1$ on $[\delta,M]$ and $0$
outside $[\delta/2,2M]$. Then $\chi R_0$ is a test function as in Step~1, and by \eqref{eq:Rbound},
\eqref{eq:truncated} and uniform convergence on compact sets,
\[
\limsup_{t\downarrow0}t^{-\kappa}\bigl|\E R_t(Y_t)-\E(\chi R_0)(Y_t)\bigr|
\le K\bigl(\delta^{d+1-\kappa}+M^{\beta-\kappa}\bigr)
\]
for a fixed $\beta\in(d,\kappa)$. The same bound holds for
$\int\E\bigl|(1-\chi)R_0\bigr|(F_0^{[n]}(y))\,\eta(\di y)$. Indeed
$F_0^{[n]}(y)\le Q_ny$, and by scaling and $\E Q_n^\kappa=1$,
\[
\int\E\min(Q_ny,\delta)^{d+1}\eta(\di y)=K\delta^{d+1-\kappa},\qquad
\int\E\bigl[(Q_ny)^{\beta};Q_ny>M\bigr]\eta(\di y)=KM^{\beta-\kappa},
\]
uniformly in $n$. With $\delta=M=1$ this also bounds the absolute integrals, since $\chi R_0$ is then
bounded and supported where $Q_ny\ge\frac12$.

Write $q_t=t^{-\kappa}\E R_t(Y_t)$ and $r_{\delta,M}=K(\delta^{d+1-\kappa}+M^{\beta-\kappa})$. Applying
\eqref{eq:testclaim} to $g=\chi R_0$ and adding the two cutoff errors,
\[
\limsup_{t\downarrow0}|q_t-C\,\mathcal I_n|\le K_{\delta,M}\,m_p^{\,n/\max(1,p)}+2r_{\delta,M}
\qquad\text{for every }n .
\]
So the upper and lower limits of $q_t$ differ by at most twice the right side. Let $n\to\infty$ first and
then $\delta\downarrow0$, $M\to\infty$. It follows that $q_t$ converges, and that $C\,\mathcal I_n$ converges to
the same limit.
\end{proof}

A cutoff on $y$ would not work. For $d<\beta<\kappa$ we have $|R_0(u)|\le Ku^\beta$ and
$F_0^{[n]}(y)\le Q_ny$, so the part $y\ge\delta$ of $\mathcal I_n$ is at most $K_\delta m_\beta^n\to0$. Yet
$\mathcal I_n$ has a nonzero limit, computed next: as $n$ grows, the integral comes from ever smaller $y$.

\subsection{Noninteger roots: the second increment}

It remains to compute $\lim\mathcal I_n$. Let $S_n=\sum_{i=0}^{n-1}Q_i$ with $Q_0=1$. By induction
\begin{equation}\label{eq:explicit}
F_0^{[n]}(y)=\frac{Q_ny}{1+S_ny},\qquad
\log\bigl(1+F_0^{[n]}(y)\bigr)=\log(1+S_{n+1}y)-\log(1+S_ny).
\end{equation}
At $t=0$ we have $B(0)=0$, so \eqref{eq:residual} gives
\begin{equation}\label{eq:telescoped}
\E R_0(F_0^{[n]}(y))=\E\bigl[\log(1+S_{n+1}y)-\log(1+S_ny)\bigr]
+\E\varphi_0(F_0^{[n+1]}(y))-\E\varphi_0(F_0^{[n]}(y)).
\end{equation}
For a function $u$ that is smooth at $0$, let $u^\circ$ be $u$ minus its Taylor polynomial of degree $d$
at $0$. We may replace each of the four terms in \eqref{eq:telescoped} by its $\circ$-version. To see
this, note that the Taylor coefficients have finite expectation because $\E S_n^\kappa<\infty$. Set $v=S_{n+2}y$. The logarithms have arguments $1+\alpha v$, and the corrector monomials
have the form $(\beta v/(1+\gamma v))^j$, with $\alpha,\beta,\gamma\in[0,1]$.
For $v\le1$ their degree-$d$ remainders are uniformly $O(v^{d+1})$. For $v\ge1$ they are
$O(1+v^d+\log(1+v))$. Both estimates give $O(v^\kappa)$. Since $\E S_{n+2}^\kappa<\infty$
for fixed $n$, taking expectations identifies the Taylor polynomial. Also, by \eqref{eq:Rbound} the left side of
\eqref{eq:telescoped} is $O(\E(Q_ny)^\kappa)=O(y^\kappa)$. So the sum of the expected Taylor polynomials
is a polynomial of degree at most $d$ that is $O(y^\kappa)$, and it vanishes.

\emph{The logarithms.} Since $(\log(1+y))^\circ$ has derivative $(-y)^d/(1+y)$, integration by parts and
scaling give, for $s>0$,
\begin{equation}\label{eq:mellin}
\int_0^\infty\bigl(\log(1+sy)\bigr)^\circ\eta(\di y)=s^\kappa(-1)^d\int_0^\infty\frac{y^{d-\kappa}}{1+y}\dd y
=\frac{\pi\,s^\kappa}{\sin(\pi\kappa)} .
\end{equation}

\emph{The corrector.} For $1\le j\le d$, substituting $u=S_ny$,
\[
\int_0^\infty\Bigl(\Bigl(\frac{Q_ny}{1+S_ny}\Bigr)^{j}\Bigr)^{\circ}\eta(\di y)=k_j\,Q_n^jS_n^{\kappa-j}
\]
with a finite constant $k_j$: the integrand is $O(u^{d+1})$ at $0$ and $O(u^d)$ at infinity. We show
that $\E Q_n^jS_n^{\kappa-j}$ converges as $n\to\infty$. Weight each multiplier by $A^\kappa$, which is
a change of probability since $\E A^\kappa=1$, and reverse the order of the $n$ multipliers. The
expectation becomes
\[
\E_\kappa\Bigl(\sum_{i=1}^n\prod_{l=1}^iA_l^{-1}\Bigr)^{\kappa-j}.
\]
It is nondecreasing in $n$. It is bounded, because $\E_\kappa A^{-(\kappa-j)}=m_j<1$, as in
\eqref{eq:Xmoments}. So the contributions of $\varphi_0(F_0^{[n+1]})$ and $\varphi_0(F_0^{[n]})$ to
$\mathcal I_n$ cancel in the limit.

Fubini's theorem applies in all these integrals by the same scaling for absolute values and
$\E Q_n^jS_n^{\kappa-j}\le(\E Q_n^\kappa)^{j/\kappa}(\E S_n^\kappa)^{1-j/\kappa}$. Therefore
\begin{equation}\label{eq:In}
\mathcal I_n=\frac{\pi}{\sin(\pi\kappa)}\,\E\bigl[S_{n+1}^\kappa-S_n^\kappa\bigr]+o(1).
\end{equation}
Finally $S_{n+1}=1+A_1S_n'$, where $S_n'$ is a copy of $S_n$ independent of $A_1$. Since
$\E A_1^\kappa=1$,
\[
\E S_{n+1}^\kappa-\E S_n^\kappa=\E\bigl[S_{n+1}^\kappa-(S_{n+1}-1)^\kappa\bigr]
\longrightarrow\E\bigl[(1+X)^\kappa-X^\kappa\bigr]=\Delta .
\]
Here $S_{n+1}\uparrow1+X$, and the integrand is dominated by $1$ if $\kappa\le1$ and by
$\kappa(1+X)^{\kappa-1}$ if $\kappa>1$. So $\mathcal I_n\to\pi\Delta/\sin(\pi\kappa)$. With
\eqref{eq:cobound}, Proposition~\ref{prop:finite} and $B(t)-P(t)=O(t^{d+1})=o(t^\kappa)$,
\[
\lim_{t\downarrow0}t^{-\kappa}\bigl(\lambda(t)-P(t)\bigr)=\frac{\pi\,C\Delta}{\sin(\pi\kappa)}
=\frac{\pi J}{\sin(\pi\kappa)} .
\]
This completes the proof of Theorem~\ref{thm:matrix}. The first copy of $\Delta$ came from the tail
constant $C$ and the second from the last telescoping step.\qed

\subsection{Integer roots of arbitrary laws}\label{sec:arbitrary}

We prove Theorem~\ref{thm:renewal} and Corollary~\ref{cor:renewal}. Let $\kappa\in\N$, and drop the
hypothesis that $\log A$ is nonarithmetic. So far it was used only through Lemma~\ref{lem:tail}. The plan is to
reduce $\lambda(t)-P(t)$ to $\E\min(tX,1)^\kappa$ and to expand that mean along the products $Q_n$. The next
lemma bounds the errors. It also replaces the uniform bound of Lemma~\ref{lem:tail}. Put $X_1=1+X$. Then $X$ has the law of $AX_1'$, where $X_1'$ is a copy of
$X_1$ independent of $A$.

\begin{lemma}\label{lem:occupation}
Let $q>\kappa$. For all $t>0$ and $x>0$,
\[
\sum_{n\ge0}\P(tQ_n>1)\le Kt^\kappa,\qquad
\sum_{n\ge0}\E\min(tQ_n,1)^q\le Kt^\kappa,\qquad
\P(X>x)\le Kx^{-\kappa}.
\]
\end{lemma}

\begin{proof}
Let $v(s)=\min(s^\kappa,s^{\kappa/2})$, which is $s^\kappa$ for $s\le1$ and $s^{\kappa/2}$ for $s>1$. If $s\le1$, then $\E v(sA)\le s^\kappa\E A^\kappa=v(s)$. If $s>1$, then
$\E v(sA)\le s^{\kappa/2}m_{\kappa/2}\le v(s)-(1-m_{\kappa/2})$. Hence
\[
(1-m_{\kappa/2})\one\{s>1\}+\E v(sA)\le v(s)\qquad(s\ge0).
\]
Apply this with $s=tQ_n$ and the independent multiplier $A_{n+1}$, take expectations and sum over $n$. This gives
$(1-m_{\kappa/2})\sum_n\P(tQ_n>1)\le v(t)\le t^\kappa$, which is the first bound. For the second,
\[
\min(s,1)^q\le2^q\sum_{j\ge0}2^{-jq}\one\{2^js>1\}.
\]
Use the first bound with $2^jt$ in place of $t$ and sum the geometric series with ratio $2^{\kappa-q}$.

For the third, let $q=\kappa+\frac12$ and
\[
\Psi(s)=\E\min(sX_1,1)^q,\qquad \psi_1(s)=\E\bigl[\min(sX_1,1)^q-\min(sX,1)^q\bigr].
\]
Then $\Psi(s)=\psi_1(s)+\E\Psi(sA)$. Iterating, $\Psi(t)=\sum_n\E\psi_1(tQ_n)$. The remainder vanishes, because
$\Psi(s)\le s^{\kappa/2}\E X_1^{\kappa/2}$ and $\E Q_n^{\kappa/2}=m_{\kappa/2}^n$. Since $sX_1-sX=s$,
\[
\psi_1(s)\le q\,s\,\E\min(sX_1,1)^{q-1}\le q\,s^{q}\,\E X_1^{\kappa-1/2},
\]
and also $\psi_1\le1$. So $\psi_1(s)\le K\min(s,1)^q$, and the second bound gives
$\P(tX_1>1)\le\Psi(t)\le Kt^\kappa$. Take $t=1/x$.
\end{proof}

Lemma~\ref{lem:coupling} and \eqref{eq:truncated} were derived from the uniform bound in
Lemma~\ref{lem:tail} alone, so they hold here. Write $h(x)=\min(x,1)^\kappa$.

\begin{proof}[Proof of Theorem~\ref{thm:renewal}]
\emph{Step 1: the residual.} The coefficient of $y^\kappa$ in $R_t$ is analytic in $t$ near $0$, so it
differs from its value at $t=0$ by $O(t)$. Since $\E h(Y_t)\le\E(tX)^{\kappa-1/2}=O(t^{\kappa-1/2})$, replacing it
by that value costs $O(t^{\kappa+1/2})$. The other errors in \eqref{eq:intstep} are $O(t^\kappa)$. With
\eqref{eq:cobound} and $B(t)-P(t)=O(t^\kappa)$ this gives
\begin{equation}\label{eq:sharpres}
\lambda(t)-P(t)=\frac{(-1)^{\kappa+1}\Delta}{\kappa}\,\E h(Y_t)+O(t^\kappa).
\end{equation}

\emph{Step 2: the nonlinearity.} We show that $0\le\E h(tX)-\E h(Y_t)\le Kt^\kappa$. The lower bound is
\eqref{eq:domination}. Let $p=\frac34\kappa$, so that $\E|tX-Y_t|^p\le Kt^\kappa$ by
Lemma~\ref{lem:coupling}. Let $0\le y\le x$. If $\kappa=1$, then $h(x)-h(y)\le\min(x-y,1)\le(x-y)^p$. If
$\kappa\ge2$, then $p>1$. With $p'=p/(p-1)$, Young's inequality gives
\[
h(x)-h(y)\le\kappa\min(x,1)^{\kappa-1}(x-y)\le\kappa\bigl[(x-y)^p+\min(x,1)^{(\kappa-1)p'}\bigr].
\]
Here $(\kappa-1)p'>\kappa$, because $p<\kappa$. So $\E\min(tX,1)^{(\kappa-1)p'}\le Kt^\kappa$ by
\eqref{eq:truncated}.

\emph{Step 3: the linear problem.} Let $H(s)=\E h(sX_1)$ and $\psi_2(s)=\E[h(sX_1)-h(sX)]$. As in the proof of
Lemma~\ref{lem:occupation}, $H(t)=\sum_{n\ge0}\E\psi_2(tQ_n)$. If $s\le1$, the truncation matters only when
$sX_1>1$. Since $X_1^\kappa-X^\kappa\le\kappa X_1^{\kappa-1}$,
\[
\bigl|\psi_2(s)-\Delta s^\kappa\bigr|\le\kappa s^\kappa\,\E\bigl[X_1^{\kappa-1};\,sX_1>1\bigr]
\le\kappa s^{\kappa+1/2}\,\E X_1^{\kappa-1/2}.
\]
If $s>1$, then $0\le\psi_2(s)\le1$. So
$|\psi_2(s)-\Delta s^\kappa\one\{s\le1\}|\le K\min(s,1)^{\kappa+1/2}$. Lemma~\ref{lem:occupation} with
$q=\kappa+\frac12$ gives
\[
H(t)=\Delta\sum_{n\ge0}\E\bigl[(tQ_n)^\kappa;\,tQ_n\le1\bigr]+O(t^\kappa)
=\Delta\,t^\kappa\,U\bigl(\log(1/t)\bigr)+O(t^\kappa).
\]
In particular $U$ is finite. Finally $\E h(tX)=H(t)-\psi_2(t)$ with
$0\le\psi_2(t)\le\Delta t^\kappa$. Combined with Step~2 and \eqref{eq:sharpres} this proves
\eqref{eq:renewal}. As $L\to\infty$, each term of \eqref{eq:U} increases to $\E Q_n^\kappa=1$, so
$U(L)\to\infty$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:renewal}]
Part (a) follows from \eqref{eq:renewal}, since $\Delta\ge1$ and $U(L)\to\infty$. For the other parts let
$W_n$ be the random walk of Lemma~\ref{lem:tail}, Step~1, with step $\xi$ of law $F$. Then
$U(L)=\sum_{n\ge0}\P_F(W_n\le L)$. We bound $U(L)$ by cutting the steps at a level $b$. For $b>0$ let $\mu_b=\E_F\min(\xi,b)$, which increases to $\mu$ as
$b\to\infty$.

\emph{Upper bound.} Let $W_n^b$ be the walk with steps $\min(\xi_i,b)$. Fix $\delta\in(0,\kappa)$, and let
$b\ge b_0$, with $b_0$ so large that $\mu_{b_0}>0$ and $\gamma:=\E_Fe^{-\delta\min(\xi,b_0)}<1$. As in
\eqref{eq:walkbound}, $\P_F(W_n^b\le y)\le e^{\delta y}\gamma^n$ for all $b\ge b_0$. Since $W_n^b\le W_n$, $U(L)$ is at most
the expected number of visits of $W^b$ to $(-\infty,L]$. Let $\tau$ be the first passage of $W^b$ above $L$.
There are $\tau$ visits before time $\tau$, and $\mu_b\,\E_F\tau=\E_FW^b_\tau\le L+b$ by Wald's identity. A visit
after time $\tau$ requires the walk to fall below $W^b_\tau$, so the expected number of these is at most
$\sum_{n\ge1}\gamma^n$. Hence
\begin{equation}\label{eq:Uupper}
U(L)\le\frac{L+b}{\mu_b}+K\qquad(b\ge b_0).
\end{equation}

\emph{Lower bound.} Now let $\tau$ be the first passage of the original walk $W_n$ above $L$, so that
$\E_F\tau\le U(L)<\infty$. Let $b=2L\ge b_0$ and $I=\inf_nW_n^b$. Then
$\P_F(I\le-y)\le e^{-\delta y}/(1-\gamma)$ for $y\ge0$. Always $W^b_\tau\ge I$. On $\{I\ge-L\}$ we have $W^b_\tau\ge L$.
Indeed, if no step up to time $\tau$ exceeds $2L$, then $W^b_\tau=W_\tau>L$. Otherwise the two walks agree before
the first such step. It starts at or above $-L$, so it takes $W_n$ above $L$ and $W_n^b$ to at least $L$, and it
is the step at time $\tau$. Wald's identity gives
\begin{equation}\label{eq:Ulower}
\mu_{2L}\,U(L)\ge\E_FW^b_\tau\ge L\,\P_F(I\ge-L)+\E_F[I;\,I<-L]=L-o(1).
\end{equation}

Let $L\to\infty$ in \eqref{eq:Uupper} with $b$ fixed, and then let $b\to\infty$. With \eqref{eq:Ulower}
this shows $U(L)/L\to1/\mu$, where $1/\infty=0$. Insert it in \eqref{eq:renewal} to get (b). For the law in (c),
$\P_F(\xi>x)=w_1/x$ for $x\ge1$ with $w_1=w\,\E V^\kappa$. So
$\mu_b\sim w_1\log b$. Taking $b=L/\log L$ in \eqref{eq:Uupper} and using \eqref{eq:Ulower},
$U(L)\sim L/(w_1\log L)$.
\end{proof}

\section{A solvable family}\label{sec:beta}

The theorem can be checked independently on a family where the stationary law is explicit. For
$b,\kappa>0$ let $A$ have the beta-prime density
\begin{equation}\label{eq:betaprime}
\frac{a^{b-1}(1+a)^{-2b-\kappa}}{\mathrm B(b,b+\kappa)}\quad(a>0),\qquad
\E A^s=\frac{\Gamma(b+s)\Gamma(b+\kappa-s)}{\Gamma(b)\Gamma(b+\kappa)}\quad(-b<s<b+\kappa).
\end{equation}
Then $\E A^\kappa=1$ and $\mu=\psi(b+\kappa)-\psi(b)$, where $\psi=\Gamma'/\Gamma$.

\paragraph{Stationary law.} The transition density of $y\mapsto A(t+y)/(1+y)$ is
\[
\frac{x^{b-1}(t+y)^{b+\kappa}(1+y)^b}{\mathrm B(b,b+\kappa)\,(t+x+y+xy)^{2b+\kappa}} .
\]
Multiplied by $w(y)=y^{b-1}(t+y)^{-b-\kappa}(1+y)^{-b}$ it is symmetric in $x$ and $y$. So the chain is
reversible with respect to $w$. To see uniqueness, couple two stationary initial states to the
same future multipliers. Their distance after $n$ steps is at most $Q_n$ times their initial
distance, so it tends to zero almost surely and the two stationary laws agree. Rescaling $y=tx$ shows that $Y_t/t$ has density proportional to
$x^{b-1}(1+x)^{-b-\kappa}(1+tx)^{-b}$. Letting $t\downarrow0$, the perpetuity $X$ has density
$x^{b-1}(1+x)^{-b-\kappa}/\mathrm B(b,\kappa)$. Hence
\begin{equation}\label{eq:hyper}
\lambda(t)=\frac{\E\bigl[(1+tX)^{-b}\log(1+tX)\bigr]}{\E(1+tX)^{-b}}
=-\frac{\partial}{\partial z}\log\Bigl[\mathrm B(b,\kappa+z)\;{}_2F_1(z,b;b+\kappa+z;1-t)\Bigr]\Big|_{z=b}.
\end{equation}
With $u=x/(1+x)$,
\[
\Delta=\frac1{\mathrm B(b,\kappa)}\int_0^1\frac{u^{b-1}-u^{b+\kappa-1}}{1-u}\dd u=\frac{\mu}{\mathrm B(b,\kappa)},
\qquad J=\frac{\mu}{\kappa\,\mathrm B(b,\kappa)^2}.
\]

\paragraph{Singular term.} Put $g(s)=(1+s)^{-b}$ and $k(s)=g(s)\log(1+s)=-\partial_bg(s)$, so that
$\lambda(t)=\E k(tX)/\E g(tX)$. For $u\in\{g,k\}$ the change of variables $s=tx$ gives
\[
\E\,u^\circ(tX)=\frac{t^\kappa}{\mathrm B(b,\kappa)}\int_0^\infty u^\circ(s)\,s^{-\kappa-1}(1+t/s)^{-b-\kappa}\dd s .
\]
Let $\kappa\notin\N$. By dominated convergence the integral tends to its value at $t=0$. For $u=g$,
$d+1$ integrations by parts and a beta integral give $\Gamma(-\kappa)\Gamma(b+\kappa)/\Gamma(b)$.
Differentiating in $b$ in that integral, with the weight $s^{-\kappa-1}$ held fixed, gives
$-\mu\,\Gamma(-\kappa)\Gamma(b+\kappa)/\Gamma(b)$ for $u=k$.

For integer $\kappa$ the integral diverges logarithmically at $t=0$. The part $s<t$ contributes $O(1)$. On
$t<s<1$, replacing $(1+t/s)^{-b-\kappa}$ by $1$ costs at most $O(\int_t^1 t\,s^{-2}\dd s)=O(1)$. So the
integral is $[s^\kappa]u(s)\,\log(1/t)+O(1)$.

Next we pass to the quotient. Write $\bar k(t)=\E k(tX)$ and $\bar g(t)=\E g(tX)$, let $\bar k_d,\bar g_d$ be the
polynomials removed by $u\mapsto u^\circ$, and let $\varsigma(t)$ be $t^\kappa$ or, for integer $\kappa$,
$t^\kappa\log(1/t)$. Then $\bar g-\bar g_d=O(\varsigma)$. Let $q_d$ be the Taylor polynomial of
$\bar k_d/\bar g_d$ of degree $d$. Since $q_d(0)=0$,
$\bar k_d-q_d\bar g=O(t^{d+1})+O(t\varsigma)=o(\varsigma)$. As $\bar g\to1$, the ratios
$(\lambda-q_d)/\varsigma$ and $(\bar k-\bar k_d)/\varsigma$ have the same limit. For $\kappa\notin\N$
the coefficient of $t^\kappa$ in $\lambda(t)$ is
\[
-\frac{\mu\,\Gamma(-\kappa)\Gamma(b+\kappa)}{\mathrm B(b,\kappa)\Gamma(b)}
=\frac{\pi\mu}{\kappa\sin(\pi\kappa)\,\mathrm B(b,\kappa)^2}=\frac{\pi J}{\sin(\pi\kappa)},
\]
by the reflection formula, in agreement with Theorem~\ref{thm:matrix}. If $\kappa\in\N$, then
$[s^\kappa]k=(-1)^{\kappa+1}\mu\,\Gamma(b+\kappa)/(\kappa!\,\Gamma(b))$. Division by
$\mathrm B(b,\kappa)$ gives $(-1)^{\kappa+1}J$ as the coefficient of $t^\kappa\log(1/t)$.
Figure~\ref{fig:one} shows the convergence numerically.

\section{Reduction to independent blocks}\label{sec:blocks}

We now turn to the detection problem and use the notation \eqref{eq:detnotation}. In every regime
$\rho(\eps)\ge\eps^2$ for small $\eps$. We assume in this section only that $n\rho(\eps)$ stays bounded,
so $n=O(\eps^{-2})$. Put
\[
B=\lceil\log^5(1/\eps)\rceil,\qquad D=\Bigl\lceil\frac{2\log(1/\eps)}{\log(1/q)}\Bigr\rceil,\qquad
B_0=B-D,\qquad N=\lfloor n/B\rfloor .
\]
Then $q^D\le\eps^2$ and $n\eps q^D=O(\eps)$.

For an infinite sequence of independent background observations with likelihood ratios
$r_1,r_2,\dots$, let
\begin{equation}\label{eq:Zi}
Z_i=\sum_{l\ge1}(1-q)q^{l-1}\prod_{j=0}^{l-1}r_{i+j} .
\end{equation}
This is the likelihood ratio of a burst that starts at site $i$ and has geometric length. It satisfies
\begin{equation}\label{eq:Zrec}
Z_i=A_i(c+Z_{i+1}),\qquad A_i=q\,r_i,
\end{equation}
so $Z_i$ has the law of $Z=cX$ and mean $1$.

\begin{proposition}\label{prop:blocks}
Suppose that $n\rho(\eps)$ is bounded. The experiment of $n$ observations with parameter $h\in[0,\hb]$
has Le Cam distance tending to $0$ from the experiment of $N$ independent blocks, in which each block
is an infinite sequence whose law has density
\begin{equation}\label{eq:blockdensity}
1+h\eps\sum_{i=1}^{B_0}(Z_i-1)
\end{equation}
with respect to $f_0^{\otimes\infty}$.
\end{proposition}

For small $\eps$ the function \eqref{eq:blockdensity} is positive because $\eps B\to0$, and it has mean
$1$. All estimates below are uniform in $h\in[0,\hb]$. Write $a=h\eps$.

\begin{proof}
\emph{Step 1: a construction of the chain.} Start the chain in state $0$ just before the first
observation. This changes the law by $O(a)$ in total variation. At each site draw an independent
attempt, successful with probability $a$, and an independent length $\ell$ with
$\P(\ell=l)=(1-q)q^{l-1}$. Accept a successful attempt at site $i$ only if the chain is in state $0$ at
$i-1$. Upon acceptance the sites $i,\dots,i+\ell-1$ are in state $1$ and site $i+\ell$ is in state $0$.
This produces the chain exactly. The observations are obtained from an iid background sequence by
overwriting the sites in state $1$ with independent draws from $f_1$.

Make three changes, each at vanishing cost. Suppress attempts in the incomplete final block and in the
last $D$ sites of the last complete block; the probability that this matters is $O(aB)$. If $N=0$, this
already gives the claim. Cap all lengths at $D$, at cost at most $naq^D$. Finally, split the possible
starting sites of each block into its \emph{interior} (the first $B_0$ sites) and its \emph{strip} (the
last $D$), and apply the acceptance rule within each interior and each strip separately. The third
change has no effect unless two successful attempts in different groups lie within $D+1$ sites of each
other. There are $O(D^2)$ such pairs of sites per block, so its cost is
$O(ND^2a^2)=O(D^2/B)=o(1)$. On the exceptional event we let the interiors overwrite the strips.

After these changes, different groups use independent attempts and lengths. A burst that starts in an
interior ends inside its block. The bursts that start in a strip stay within a window of $2D$ sites,
and windows of different strips are disjoint.

\emph{Step 2: the density of one group.} Fix an exponent $p\in(1,2)$ with $\E_0A^p<1$. In the heavy and
critical regimes take $p<\kappa$. In the regular regime $\E_0A^p\le(\E_0A^2)^{p/2}<1$. Then
$\|Z\|_p<\infty$ under the null. Let $Z_i^D$ be the likelihood ratio of a burst at $i$ with length
capped at $D$. It is the conditional expectation of $Z_i$ given the $D$ observations from site $i$ on, so
$\|Z_i^D\|_p\le\|Z\|_p$. Let $G$ be a group of $s\le B$ consecutive starting sites and let $L_G$ be the
density of the record in which only this group is active. We claim
\begin{equation}\label{eq:linear}
\Bigl\|L_G-1-a\sum_{i\in G}(Z_i^D-1)\Bigr\|_p\le K(as)^2 .
\end{equation}
Decompose $L_G$ by the set of accepted starts. No start has probability $(1-a)^s=1-as+O((as)^2)$. One
accepted start at $i$ with a given length contributes $a$ times the length probability and likelihood
ratio, times the probability of no other accepted start, which lies between $(1-a)^{s-1}$ and $1$. So
the terms with one start sum to $a\sum_iZ_i^D$ up to an error of norm $K(as)^2$. For $k\ge2$ starts at
given sites, drop the factors for the absence of other starts. What remains is at most $a^k$ times a
product of $k$ partial sums of the series for $Z_i^D$. In each one the length is restricted so that the
burst ends before the next start. These factors depend on disjoint sets of observations, so they are
independent under the null and the norm of the product is at most $K^k$. Summing $\binom sk(aK)^k$ over
$k\ge2$ proves \eqref{eq:linear}.

For $x\ge0$ and $y\ge\frac12$ we have $(\sqrt x-\sqrt y)^2\le K|x-y|^p$; consider $|x-y|\le1$ and
$|x-y|>1$ separately. Replacing $L_G$ by its linearization in all $N$ interiors, or in all strips,
therefore changes the product law by at most
\begin{equation}\label{eq:hell1}
H^2\le KN(aB)^{2p}\le K\eps^{2p-2}B^{2p-1}\longrightarrow0 .
\end{equation}

\emph{Step 3: removing the strips.} Consider the record in which only the strips are active. By
\eqref{eq:linear}, convexity of $x\mapsto(\sqrt x-1)^2$ and Jensen's inequality, first over the $D$
starting positions and then for the conditional expectation defining $Z_i^D$, one linearized strip has
\[
H^2\le\E_0\Bigl(\sqrt{1+u(Z-1)}-1\Bigr)^2,\qquad u=aD .
\]
Since $(\sqrt{1+x}-1)^2\le\min(x^2,|x|)$ for $x\ge-1$, this is at most
$K\bigl(u^2+\E_0\min((uZ)^2,uZ)\bigr)$. By Lemma~\ref{lem:tail} in the heavy and critical regimes, and by
finite variance in the regular regime, this is $O(u^\kappa)$, $O(u^2\log(1/u))$ and $O(u^2)$
respectively. Summing over the $N\le n/B$ strips gives
\begin{equation}\label{eq:strips}
H^2\le K\,\frac nB\,\rho(\eps)\,D^2=O\bigl(\log^{-3}(1/\eps)\bigr).
\end{equation}
Together with \eqref{eq:hell1}, the strip-only record is within $o(1)$ of pure background in total
variation.

For fixed $h$, activating the interiors is a Markov kernel applied to the strip-only record, namely the
random overwriting of Step~1. The same kernel applied to pure background gives the record in which only
the interiors are active. Kernels contract total variation, so the strips can be dropped. This kernel
may depend on $h$, because we only compare two laws on the same space.

\emph{Step 4: conclusion.} The active interiors are independent across blocks. By \eqref{eq:hell1} each
may be given its linearized density. Replacing $Z_i^D$ by $Z_i$ costs at most $aB_0q^D$ in total
variation per block, hence at most $naq^D=o(1)$ in all. To pass from the $n$ observations to $N$
infinite sequences, append independent background to each block and discard the incomplete block. For
the reverse direction, truncate each sequence to its first $B$ terms and add background for the
incomplete block. These kernels do not depend on $h$.
\end{proof}

\begin{remark}
For fixed $h>0$ and $n\asymp1/\rho(\eps)$, the expected number of bursts that start in a strip is of order
$n\eps D/B$, which tends to infinity in every regime. So strip bursts do occur. They carry a vanishing share
of the information, which is why Step~3 works with Hellinger distance and not with the probability of a
strip burst.
\end{remark}

\section{Proof of Theorem~\ref{thm:detection} and Corollary~\ref{cor:risk}}\label{sec:proofdetection}

Let $n\rho(\eps)\to\tau\in(0,\infty)$. By Proposition~\ref{prop:blocks} it suffices to treat the block
experiment. Then $NB_0\,\rho(\eps)\to\tau$.

\subsection{The characteristic function of one block}

Work under $h=0$. Reversing the order of the sites in \eqref{eq:Zrec}, we may write the $Z$'s of one
block as a stationary sequence $Z_0,Z_1,\dots$ with $Z_i=A_i(c+Z_{i-1})$, where $A_i$ is independent of
$Z_0,\dots,Z_{i-1}$. Put $\Sigma_j=\sum_{i=0}^{j-1}(Z_i-1)$. The log likelihood ratio of $h$ in one block
is $\log(1+h\eps\Sigma_{B_0})$. Fix parameters $h_1,\dots,h_k\in[0,\hb]$, which may depend on $\eps$
and converge, and real numbers $\omega_1,\dots,\omega_k$. Let
\begin{equation}\label{eq:g}
g(x)=\exp\Bigl(i\sum_l\omega_l\log(1+h_lx)\Bigr)-1-ix\sum_l\omega_lh_l .
\end{equation}
Then $g(0)=g'(0)=0$. Since $\eps B\to0$, all arguments of $g$ below lie in a fixed half-line on which
$1+h_lx\ge\frac12$, and there $g',g'',g'''$ are bounded uniformly in $\eps$. Because
$\E_0\Sigma_{B_0}=0$, the characteristic function of the vector of log likelihood ratios of one block is
\begin{equation}\label{eq:cf}
1+\E_0\,g(\eps\Sigma_{B_0}).
\end{equation}

\begin{lemma}\label{lem:block}
As $\eps\downarrow0$,
\[
\frac{\E_0\,g(\eps\Sigma_{B_0})}{B_0\,\rho(\eps)}\longrightarrow
\begin{cases}
c^\kappa\kappa J\displaystyle\int_0^\infty g(x)\,x^{-1-\kappa}\dd x&\text{heavy},\\[1.4ex]
\tfrac12I\,g''(0)&\text{critical and regular},
\end{cases}
\]
where $g$ on the right is \eqref{eq:g} at the limiting parameters.
\end{lemma}

\begin{proof}
We build the block one site at a time. By stationarity, deleting $Z_0$ from $\Sigma_j$ leaves a variable
with the law of $\Sigma_{j-1}$. So $\E_0g(\eps\Sigma_{B_0})=\sum_{j=1}^{B_0}\delta_j$ with
$\delta_j=\E_0g(\eps\Sigma_j)-\E_0g(\eps(\Sigma_j-Z_0+1))$. Write $z=Z_0$, $Q_i=\prod_{l=1}^iA_l$ and
$Z_i=Q_iz+U_i$, where $U_i$ is the same recursion started from $0$. Let
\[
T=\sum_{i=1}^{j-1}Q_i,\qquad R=\sum_{i=1}^{j-1}(U_i-1).
\]
The pair $(T,R)$ is independent of $z$, $\E_0|R|\le2j$, and $T\le T_\infty$ for a variable $T_\infty$ with
the law of $X$, whose mean is finite. With $\beta=\eps R$,
\begin{equation}\label{eq:delta}
\delta_j=\E_0\bigl[g\bigl(\beta+\eps(z(1+T)-1)\bigr)-g(\beta+\eps zT)-\eps(z-1)g'(\beta)\bigr].
\end{equation}
The last term has mean zero because $\E_0z=1$ and $z$ is independent of $\beta$. Subtracting it is
essential in the Gaussian regimes.

\emph{Heavy and critical regimes.} Let $x=\eps z$ and
$\Lambda_\beta(x,T)=g(\beta+x(1+T))-g(\beta+xT)-xg'(\beta)$. Since $g''$ is bounded, replacing the
bracket in \eqref{eq:delta} by $\Lambda_\beta(x,T)$ costs at most $K\eps(\eps+x(1+T))$, which has mean
$O(\eps^2)=o(\rho)$. Writing $\Lambda_\beta-\Lambda_0$ as an integral over $[xT,x(1+T)]$ and using the
bounds on $g',g'',g'''$,
\begin{equation}\label{eq:Lambda}
\begin{aligned}
|\Lambda_\beta(x,T)-\Lambda_0(x,T)|&\le K\min(1,|\beta|)\,x\min\bigl(1,x(1+T)\bigr),\\
|\Lambda_0(x,T)|&\le Kx\min\bigl(1,x(1+T)\bigr).
\end{aligned}
\end{equation}
By Lemma~\ref{lem:tail}, $\E_0[x\min(1,x)]=O(\rho)$. As $\sup_{j\le B_0}\E_0|\beta|\le2\eps B\to0$ and
$1+T_\infty$ is integrable, truncating $T_\infty$ shows that $\E_0[\min(1,|\beta|)(1+T)]\to0$ uniformly in
$j\le B_0$, although $\beta$ and $T$ are dependent. So
$\delta_j=\E_0\Lambda_0(\eps z,T)+o(\rho)$ uniformly in $j\le B_0$.

The variable $z$ has the law of $cX$, so $\P_0(z>s)\sim C_zs^{-\kappa}$ with
$C_z=c^\kappa\Delta/(\kappa\mu)$. In the heavy regime the scaled measures $\eps^{-\kappa}\P_0(\eps z\in\di x)$
converge vaguely to $C_z\kappa x^{-1-\kappa}\dd x$, and \eqref{eq:Lambda} controls both ends, since
$1<\kappa<2$. For fixed $T$, by scaling,
\[
\eps^{-\kappa}\,\E_0\bigl[\Lambda_0(\eps z,T)\mid T\bigr]\longrightarrow
C_z\kappa\bigl((1+T)^\kappa-T^\kappa\bigr)\int_0^\infty g(x)\,x^{-1-\kappa}\dd x .
\]
In the critical regime $\E_0[z^2;z\le1/\eps]\sim2C_z\log(1/\eps)$, while
$\eps^3\E_0[z^3;z\le1/\eps]$ and $\eps\E_0[z;z>1/\eps]$ are $O(\eps^2)$. Taylor's formula on
$\eps z\le1$ and \eqref{eq:Lambda} on $\eps z>1$ give
\[
\frac{\E_0[\Lambda_0(\eps z,T)\mid T]}{\eps^2\log(1/\eps)}\longrightarrow
\tfrac12g''(0)\bigl((1+T)^2-T^2\bigr)\,2C_z .
\]
It remains to average over $T$ and $j$. As $j\to\infty$, $T$ increases to $T_\infty$, which has the law of
$X$. Both limits are uniform on $\{T_\infty\le M\}$ for each $M$, and the normalized conditional expectations are at
most $K(1+T_\infty)$, which is integrable. So $\delta_j/\rho$ converges along every $j(\eps)\to\infty$ with
$j\le B_0$. The limits are
$c^\kappa(\Delta^2/\mu)\int_0^\infty g(x)x^{-1-\kappa}\dd x$ in the heavy regime and
$\tfrac12g''(0)c^2\Delta^2/\mu$ in the critical regime. The ratios $\delta_j/\rho$ are bounded, so the average over $j\le B_0$ has the same limit. These are the
claimed constants, since $\Delta^2/\mu=\kappa J$ and $I_{\mathrm{crit}}=c^2\Delta^2/\mu$.

\emph{Regular regime.} Divide \eqref{eq:delta} by $\eps^2$. Writing the bracket as the integral of
$g'(\beta+s)-g'(\beta)$ between $s=\eps zT$ and $s=\eps(z(1+T)-1)$ bounds the quotient by
$K(1+z)^2(1+T_\infty)$. This is integrable, since $z$ and $T_\infty$ may be taken independent. As $\beta\to0$ in probability, dominated
convergence gives, when $j\to\infty$,
\[
\eps^{-2}\delta_j\longrightarrow\tfrac12g''(0)\,\E_0\bigl[(z-1)^2+2z(z-1)T_\infty\bigr]
=\tfrac12g''(0)\Var_0(Z)\,(1+2\E_0X),
\]
and $1+2\E_0X=1+2q/(1-q)=(1+q)/(1-q)$. No moment above the second is used. The formula for
$\Var_0(Z)$ in \eqref{eq:info} follows from \eqref{eq:Zrec}: with $m=\E_0A^2=q^2\E_0r^2$ one has
$\E_0Z^2=m(c^2+2c+\E_0Z^2)$.
\end{proof}

\subsection{Convergence of the experiments}

By independence of the $N$ blocks, the characteristic function of the vector of log likelihood
ratios is $(1+u_\eps)^N$, with $u_\eps=\E_0g(\eps\Sigma_{B_0})$.
By \eqref{eq:cf} and Lemma~\ref{lem:block}, $u_\eps\to0$ and $Nu_\eps$ converges.
Using the branch of the logarithm near one gives $N\log(1+u_\eps)=Nu_\eps+o(1)$.
The resulting characteristic exponent converges to
\[
\int_0^\infty g\dd\nu\quad\text{(heavy)},\qquad \tfrac12\tau I\,g''(0)\quad\text{(critical and regular)}.
\]
In the second case $g''(0)=-\bigl(\sum_l\omega_lh_l\bigr)^2-i\sum_l\omega_lh_l^2$, which is the exponent for
the log likelihood ratios $h\sqrt{\tau I}\,\xi-\tfrac12h^2\tau I$ with $\xi$ standard normal. In the first
case it is the characteristic exponent of \eqref{eq:poissonL}. The compensated integral there exists in
$L^2$ because $\log^2(1+hx)$ is $\nu$-integrable, and the drift integral converges absolutely.

The limits $L_h$ have mean $1$. This is clear in the Gaussian case. In the Poisson case, restrict the
measure to $(\delta,\infty)$. The restricted likelihoods have mean $1$. For $1<p<\kappa$ they are bounded
in $L^p$, because $\int[(1+hx)^p-1-phx]\,\nu(\di x)<\infty$, so they converge in $L^1$ as
$\delta\downarrow0$. On each set $(\delta,\infty)$ the change of measure by $L_h$ gives a Poisson measure with
intensity $(1+hx)\nu$. Hence $L_h$ is the density of the experiment in
Theorem~\ref{thm:detection}(i) with respect to $h=0$.

\emph{Finite sets of parameters.} Let $h_0=0,h_1,\dots,h_k$ be fixed. The vectors of likelihood ratios
converge in law under $h=0$, and each coordinate is nonnegative with mean $1$ before and after the
limit. So the coordinates are uniformly integrable, and by Skorokhod's theorem the vectors can be
coupled so that they converge in $L^1$. Disintegrate this coupling. Given an observation in one
experiment, compute its likelihood vector, draw the coupled vector of the other experiment, and then
draw an observation of the other experiment from its null law conditioned on that vector. All spaces are
standard Borel, so these conditional laws exist. This defines Markov kernels in both directions that do
not depend on the parameter. At $h_l$ the total variation error is at most half the $L^1$ distance of
the $l$-th coordinates, which tends to $0$.

\emph{Uniformity in $h$.} If $h_\eps$ and $h_\eps'$ converge to the same limit, Lemma~\ref{lem:block} with
moving parameters shows that the two likelihood ratios have the same joint limit. By uniform
integrability the total variation distance between the two laws tends to $0$. By compactness, the
families are asymptotically equicontinuous in total variation on $[0,\hb]$. The limit families are
continuous in total variation: this is clear for normal laws, and for Poisson measures it follows from
\[
H^2\le\int\bigl(\sqrt{1+hx}-\sqrt{1+h'x}\bigr)^2\nu(\di x)
\]
and dominated convergence. Applying the finite case to increasingly fine grids proves
Theorem~\ref{thm:detection}.\qed

\subsection{Testing error}

\begin{proof}[Proof of Corollary~\ref{cor:risk}]
Composing a test with a kernel changes each error probability by at most the total variation error of
the kernel. So the least testing error is continuous for the Le Cam distance, and it suffices to
compute it in the limit experiment. Consider the test that rejects when $L_{h_-}>1$. We show that its miss
probability is largest at $h_-$. For normal laws this is monotonicity under translation. For the Poisson
experiment, a measure with parameter $h>h_-$ is obtained from one with parameter $h_-$ by adding an
independent Poisson measure of intensity $(h-h_-)x\,\nu(\di x)$. This increases $\log L_{h_-}$ by
$\sum\log(1+h_-x)$ over the added points. The increase is nonnegative, and it is almost surely finite
because $\int x\log(1+h_-x)\,\nu(\di x)<\infty$. The identity is clear on $(\delta,\infty)$ and passes to
the limit $\delta\downarrow0$. Therefore the worst total error of this test is its error in testing $0$
against $h_-$, which is $\E_0\min(1,L_{h_-})$ by the Neyman--Pearson lemma. No test can do better, since every
test must face $h_-$. In the normal case the value is $2\Phi(-\frac12h_-\sqrt{\tau I})$.

Now let $n\rho(\eps)\to0$. For each fixed $\tau>0$ we have $n\le n'$ for small $\eps$, where
$n'\rho(\eps)\to\tau$. The testing error is nonincreasing in the sample size, so its lower limit is at least
the value at exposure $\tau$. That value tends to $1$ as $\tau\downarrow0$. In the Poisson case this follows
from the affinity
\begin{equation}\label{eq:affinity}
\E_0\sqrt{L_{h_-}}=\exp\Bigl(-\tfrac12\int\bigl(\sqrt{1+h_-x}-1\bigr)^2\nu(\di x)\Bigr),
\end{equation}
where the exponent is a finite negative multiple of $\tau$, and from $1-\TV\ge1-\sqrt{1-(\E_0\sqrt{L_{h_-}})^2}$.
If $n\rho(\eps)\to\infty$, compare in the same way with large fixed $\tau$ and use
$1-\TV\le\E_0\sqrt{L_{h_-}}\to0$.
\end{proof}

\section{Relative entropy and the matrix product}\label{sec:entropy}

\subsection{The likelihood as a matrix product}

Under $P_0^{(n)}$, let $u_k$ and $v_k$ be the likelihoods of the first $k$ observations relative
to $f_0^{\otimes k}$, restricted to the current state being $0$ and $1$. They start from the stationary
law, $u_0=(1-q)/(1-q+a)$ and $v_0=a/(1-q+a)$, and satisfy
\begin{equation}\label{eq:uv}
u'=(1-a)u+(1-q)v,\qquad v'=r\,(au+qv).
\end{equation}
Put $y=(1-q)v/((1-a)u)$ and $t=ca/(1-a)$. A short calculation gives
\begin{equation}\label{eq:yrec}
u'=(1-a)\,u\,(1+y),\qquad y'=\frac{A}{1-a}\cdot\frac{t+y}{1+y},\qquad y_0=\frac a{1-a} .
\end{equation}
This is the recursion \eqref{eq:F} with multiplier $\tilde A=A/(1-a)$ and coupling $t$, which is less than
$1$ for small $a$. The likelihood is $u_n+v_n=u_n\bigl(1+\frac{1-a}{1-q}y_n\bigr)$.

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
Let $\tilde\lambda(t)=\E_0\log(1+\tilde Y_t)$ for the stationary solution of \eqref{eq:yrec}. For small $a$
the maps contract in mean by the factor $\gamma=q/(1-a)<1$, and $\E_0y_k$ and $\E_0\tilde Y_t$ are $O(a)$,
uniformly in $k$. Hence $|\E_0\log(1+y_k)-\tilde\lambda(t)|\le K\gamma^ka$. Since
$\KL(P_0^{(n)}\|P_a^{(n)})=-\E_0\log(u_n+v_n)$, summing over $k<n$ and bounding the two boundary terms by
$O(a)$ gives
\begin{equation}\label{eq:rate}
\KL(P_0^{(n)}\,\|\,P_a^{(n)})=n\,e(a)+O(a),\qquad e(a)=-\log(1-a)-\tilde\lambda(t).
\end{equation}

\emph{Heavy and critical regimes.} Let $\lambda(t)$ be the exponent for the multiplier $A$ at the same $t$.
Changing the multiplier from $A$ to $\tilde A$ alters one step by at most $\frac{a}{1-a}A(t+Y_t)$, whose mean
is $O(a^2)$. By contraction $\tilde\lambda(t)=\lambda(t)+O(a^2)$. Theorem~\ref{thm:matrix} applies with $d=1$ and
$\ell_1=q/(1-q)$. Here $\ell_1t=a/(1-a)$, and $-\log(1-a)-a/(1-a)=O(a^2)$. Since $a^2=o(\rho(a))$, only the
singular term remains:
\[
e(a)=-\frac{\pi J}{\sin(\pi\kappa)}\,t^\kappa(1+o(1))\quad\text{or}\quad e(a)=J\,t^2\log(1/t)\,(1+o(1)),
\]
with $t\sim ca$. In the heavy regime $\sin(\pi\kappa)<0$. This is \eqref{eq:entropy}.

\emph{Regular regime.} Let $Y=\tilde Y_t$ and $b_j=\E_0\tilde A^j$ for $j=1,2$. For small $a$, $b_2$ is bounded
away from $1$, and $Y/t$ is dominated by an affine perpetuity with finite second moment that does not depend on
$a$. So $(Y/t)^2$ is uniformly integrable, and expanding the stationarity relations to second order gives
\[
\begin{aligned}
\E_0Y&=b_1\bigl(t+\E_0Y-t\,\E_0Y-\E_0Y^2\bigr)+o(t^2),\\
\E_0Y^2&=b_2\bigl(t^2+2t\,\E_0Y+\E_0Y^2\bigr)+o(t^2),\\
\tilde\lambda(t)&=\E_0Y-\tfrac12\E_0Y^2+o(t^2).
\end{aligned}
\]
Solving,
\begin{equation}\label{eq:second}
\tilde\lambda(t)=\frac{b_1}{1-b_1}\,t-\frac{(1+b_1)^2b_2+2b_1^2(1-b_2)}{2(1-b_1)^2(1-b_2)}\,t^2+o(t^2).
\end{equation}
Insert $b_1=q/(1-a)$, $b_2=\E_0A^2/(1-a)^2$ and $t=ca/(1-a)$ in \eqref{eq:rate}. The terms of order $a$ cancel,
and the coefficient of $a^2$ is
\[
\frac{(1+q)(\E_0r^2-1)}{2(1-q)(1-\E_0A^2)}=\tfrac12I_{\mathrm{reg}}.\qedhere
\]
\end{proof}

\subsection{Agreement with the limit experiments}\label{sec:agreement}

Theorems~\ref{thm:detection} and~\ref{thm:entropy} are proved by different means, so comparing them checks both
constants. Let $a=h\eps$ and $n\rho(\eps)\to\tau$. The relative entropy of $N(0,1)$ from
$N(h\sqrt{\tau I},1)$ is $\frac12\tau h^2I$, which equals $\lim n\,e(h\eps)$ in the critical and regular
regimes. In the Poisson experiment the relative entropy of parameter $0$ from parameter $h$ is
\[
\int\bigl[hx-\log(1+hx)\bigr]\nu(\di x)
=\tau c^\kappa\kappa J\,h^\kappa\cdot\frac1\kappa\int_0^\infty\frac{x^{1-\kappa}}{1+x}\dd x
=\frac{\pi\,\tau c^\kappa J\,h^\kappa}{|\sin(\pi\kappa)|},
\]
after integration by parts, and this equals $\lim n\,e(h\eps)$ in the heavy regime. This gives the singular
coefficient of the Lyapunov exponent a statistical meaning: it is the rate at which pure noise accumulates
evidence against rare bursts.

\section{Formal verification and reproducibility}\label{sec:lean}

Theorems~\ref{thm:matrix}, \ref{thm:detection}, \ref{thm:entropy} and~\ref{thm:renewal} and
Corollaries~\ref{cor:risk} and~\ref{cor:renewal} are proved in Lean~4 with Mathlib \cite{Lean4,Mathlib}. The file to read is
\lean{Challenge.lean}. It states the results from Mathlib alone, without reference to the proof library.
The corrected frozen package at the commit indicated below was verified and registered in the Palomar
registry, entry \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000039\&version=1}{PALOMAR-2026-12-23-000039, version 1}.
The corrected comparator scope contains eleven named statements, using only the three standard axioms
(propositional extensionality, choice and quotient soundness). Table~\ref{tab:lean} lists nine of them;
the other two are the example-law and Poisson-uniqueness statements discussed below.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Regime & Statement in \lean{Challenge.lean}\\
\midrule
Theorem~\ref{thm:matrix} & $\kappa>0$, nonarithmetic law & \lean{matrix_coefficient}\\
Theorem~\ref{thm:renewal} with Corollary~\ref{cor:renewal}(a) & integer $\kappa$, any law & \lean{renewal_law}\\
Corollary~\ref{cor:renewal}(b), (c) & integer $\kappa$, any law & \lean{renewal_size}\\
\addlinespace
Theorem~\ref{thm:detection} with Corollary~\ref{cor:risk} & regular & \lean{detection_regular}\\
 & critical & \lean{detection_critical}\\
 & heavy & \lean{detection_heavy}\\
\addlinespace
Theorem~\ref{thm:entropy} & regular & \lean{reverse_entropy_regular}\\
 & critical & \lean{reverse_entropy_critical}\\
 & heavy & \lean{reverse_entropy_heavy}\\
\bottomrule
\end{tabular}
\caption{The formally verified statements.}
\label{tab:lean}
\end{table}

A further statement, \lean{example_law_exists}, confirms that the law in Corollary~\ref{cor:renewal}(c) satisfies the
hypotheses for every integer $\kappa$. The formal statements differ from the text in three places.
\begin{itemize}
\item The corrected Poisson specification explicitly requires a probability law, no mass on $(-\infty,0]$
and finite mass on every $(s,\infty)$, $s>0$, both for the intensity and, almost surely, for its realizations.
Its Laplace identity is quantified over bounded nonnegative measurable tests vanishing on $(-\infty,s]$
for some $s>0$, as stated after Theorem~\ref{thm:detection}. The separate \lean{poisson_law_unique}
theorem requires the intensity support and finite-upper-tail hypotheses and proves uniqueness for this
precise class. In \lean{detection_heavy} the actual power-law intensity multiplied by $1+hx$ satisfies
these conditions. This corrects the original formal specification; it is not a claim that the old,
less constrained predicate was sufficient.
\item In the heavy regime the limiting testing error is the least error for testing $0$ against $h_-$
in the limit experiment. Its value $\E_0\min(1,L_{h_-})$, with $L_h$ given by \eqref{eq:poissonL}, is
derived in the text.
\item In the detection statements $I_{\mathrm{crit}}$ and $I_{\mathrm{reg}}$ appear in their first
forms in \eqref{eq:info}. The second forms are derived in the text.
\end{itemize}
The library contains further formal proofs that are not among the compared statements. They cover
Corollary~\ref{cor:havret}(a), the vanishing of the singular coefficient for the explicit law of
Corollary~\ref{cor:havret}(b) at every $\kappa>0$, formulas \eqref{eq:k1} and \eqref{eq:k2}, the second
forms in \eqref{eq:info}, Example~\ref{ex:gauss}, the entropies of the limit experiments,
Lemma~\ref{lem:tail} and Proposition~\ref{prop:blocks}. Formula \eqref{eq:poissonL}, the hypergeometric form in
\eqref{eq:hyper} and the singular term of Section~\ref{sec:beta} are not in the library. They are proved in the text.

\paragraph{Numerical checks.} Short scripts compare ten coefficients of the solvable family with their
exact values (relative discrepancy below $4\times10^{-10}$), test detailed balance in rational
arithmetic, compare finite-record likelihoods and block variances with direct enumeration, verify the
formulas of Example~\ref{ex:gauss}, and generate Figure~\ref{fig:one}. No proof uses them.

\paragraph{Availability.} The corrected registered Lean files and scripts are at the
\href{https://github.com/jjtripodo-lgtm/rare-excursion-lean/tree/7a4387f793c27c21f8ee4944fed01f296f56baaf}{exact public repository commit}
\lean{7a4387f793c27c21f8ee4944fed01f296f56baaf}, for Lean 4.36.0 and Mathlib commit
\lean{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. This revision supersedes the original formal-specification pin,
not the original manuscript's mathematical results.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item \emph{Rates.} For $0<\kappa<1$ and the laws treated in \cite{GenoveseGiacominGreenblatt} the error in
\eqref{eq:main} is a power of $t$. When $\mu<\infty$ and $\kappa\notin\N$, what is the optimal rate in general,
and how does it depend on the law of $A$?
\item \emph{Arithmetic laws.} If $\kappa\notin\N$ and $\log A$ lives on a lattice, log-periodic oscillations are
expected in place of a constant \cite{DerridaHilhorst,Havret}. At integer roots there are none at leading order
(Corollary~\ref{cor:renewal}). In the heavy regime, do the detection limits then exist only along geometric
subsequences of $\eps$?
\item \emph{Unknown persistence.} With $f_0$ and $f_1$ known and $q$ unknown in a compact interval
inside the heavy regime, can one test attain the oracle detection scale for every $q$?
If adaptation costs a slowly varying factor, what is its sharp order?
\end{enumerate}

\section*{Acknowledgments}

AI systems were used extensively in this work: in exploring and deriving the results, in writing the Lean
development, in computation and checking, and in preparing the manuscript. The author takes responsibility for
its content.


\begin{thebibliography}{99}\small

\bibitem{BajovicEtAl} D. Bajovi\'c, K. He, L. Stankovi\'c, D. Vukobratovi\'c and V. Stankovi\'c,
\emph{Optimal detection and error exponents for hidden semi-Markov models}, IEEE J. Sel. Topics Signal
Process. \textbf{12} (2018), 1077--1092.
\href{https://doi.org/10.1109/JSTSP.2018.2851506}{doi:10.1109/JSTSP.2018.2851506}.

\bibitem{Bartkiewicz} K. Bartkiewicz, A. Jakubowski, T. Mikosch and O. Wintenberger, \emph{Stable limits for
sums of dependent infinite variance random variables}, Probab. Theory Related Fields \textbf{150} (2011),
337--372. \href{https://arxiv.org/abs/0906.2717}{arXiv:0906.2717}.

\bibitem{BuraczewskiLD} D. Buraczewski, E. Damek, T. Mikosch and J. Zienkiewicz, \emph{Large deviations for
solutions to stochastic recurrence equations under Kesten's condition}, Ann. Probab. \textbf{41} (2013),
2755--2790. \href{https://arxiv.org/abs/1307.6677}{arXiv:1307.6677}.

\bibitem{BuraczewskiBook} D. Buraczewski, E. Damek and T. Mikosch, \emph{Stochastic Models with Power-Law
Tails: The Equation $X=AX+B$}, Springer, 2016.

\bibitem{CaiWu} T. T. Cai and Y. Wu, \emph{Optimal detection of sparse mixtures against a given null
distribution}, IEEE Trans. Inform. Theory \textbf{60} (2014), 2217--2232.
\href{https://arxiv.org/abs/1211.2265}{arXiv:1211.2265}.

\bibitem{CollinEtAl} O. Collin, G. Giacomin, R. L. Greenblatt and Y. Hu, \emph{On the Lyapunov exponent for the
random field Ising transfer matrix, in the critical case}, Ann. Henri Poincar\'e (2025).
\href{https://doi.org/10.1007/s00023-025-01589-5}{doi:10.1007/s00023-025-01589-5}.

\bibitem{CometsGiacominGreenblatt} F. Comets, G. Giacomin and R. L. Greenblatt, \emph{Continuum limit of random
matrix products in statistical mechanics of disordered systems}, Comm. Math. Phys. \textbf{369} (2019),
171--219. \href{https://arxiv.org/abs/1712.09373}{arXiv:1712.09373}.

\bibitem{DannemannHolzmann} J. Dannemann and H. Holzmann, \emph{Likelihood ratio testing for hidden Markov
models under non-standard conditions}, Scand. J. Statist. \textbf{35} (2008), 309--321.
\href{https://doi.org/10.1111/j.1467-9469.2007.00587.x}{doi:10.1111/j.1467-9469.2007.00587.x}.

\bibitem{DerridaHilhorst} B. Derrida and H. J. Hilhorst, \emph{Singular behaviour of certain infinite products of
random $2\times2$ matrices}, J. Phys. A \textbf{16} (1983), 2641--2654.
\href{https://doi.org/10.1088/0305-4470/16/12/013}{doi:10.1088/0305-4470/16/12/013}.

\bibitem{DitzhausJanssen} M. Ditzhaus and A. Janssen, \emph{Detectability of nonparametric signals: higher
criticism versus likelihood ratio}, Electron. J. Statist. \textbf{12} (2018), 4094--4137.
\href{https://doi.org/10.1214/18-EJS1502}{doi:10.1214/18-EJS1502}.

\bibitem{DonohoJin} D. Donoho and J. Jin, \emph{Higher criticism for detecting sparse heterogeneous mixtures},
Ann. Statist. \textbf{32} (2004), 962--994.

\bibitem{GassiatKeribin} E. Gassiat and C. K\'eribin, \emph{The likelihood ratio test for the number of
components in a mixture with Markov regime}, ESAIM Probab. Statist. \textbf{4} (2000), 25--52.
\href{https://www.numdam.org/item/PS_2000__4__25_0/}{Numdam}.

\bibitem{GenoveseGiacominGreenblatt} G. Genovese, G. Giacomin and R. L. Greenblatt, \emph{Singular behavior of the
leading Lyapunov exponent of a product of random $2\times2$ matrices}, Comm. Math. Phys. \textbf{351} (2017),
923--958. \href{https://arxiv.org/abs/1602.03633}{arXiv:1602.03633}.

\bibitem{GiacominGreenblatt} G. Giacomin and R. L. Greenblatt, \emph{Lyapunov exponent for products of random
Ising transfer matrices: the balanced disorder case}, ALEA Lat. Am. J. Probab. Math. Stat. \textbf{19} (2022),
701--728. \href{https://arxiv.org/abs/2105.00018}{arXiv:2105.00018}.

\bibitem{Goldie} C. M. Goldie, \emph{Implicit renewal theory and tails of solutions of random equations}, Ann.
Appl. Probab. \textbf{1} (1991), 126--166.

\bibitem{Havret} B. Havret, \emph{Regular expansion for the characteristic exponent of a product of $2\times2$
random matrices}, Math. Phys. Anal. Geom. \textbf{22} (2019), Art.~15.
\href{https://arxiv.org/abs/1804.06166v2}{arXiv:1804.06166v2}.

\bibitem{Ingster} Yu. I. Ingster, \emph{Some problems of hypothesis testing leading to infinitely divisible
distributions}, Math. Methods Statist. \textbf{6} (1997), 47--69.

\bibitem{JakubowskiSzewczak} A. Jakubowski and Z. S. Szewczak, \emph{Truncated moments of perpetuities and a new
central limit theorem for GARCH processes without Kesten's regularity}, Stochastic Process. Appl. \textbf{131}
(2021), 151--171.
\href{https://arxiv.org/abs/2004.12355}{arXiv:2004.12355}.

\bibitem{JanssenMilbrodtStrasser} A. Janssen, H. Milbrodt and H. Strasser, \emph{Infinitely Divisible Statistical
Experiments}, Lecture Notes in Statistics \textbf{27}, Springer, 1985.

\bibitem{KasaharaShimotsu} H. Kasahara and K. Shimotsu, \emph{Testing the number of regimes in
Markov regime switching models}, \href{https://arxiv.org/abs/1801.06862}{arXiv:1801.06862}.

\bibitem{Kesten} H. Kesten, \emph{Random difference equations and renewal theory for products of random
matrices}, Acta Math. \textbf{131} (1973), 207--248.

\bibitem{Kevei} P. Kevei, \emph{A note on the Kesten--Grincevi\v{c}ius--Goldie theorem}, Electron. Commun. Probab.
\textbf{21} (2016), no.~51, 1--12. \href{https://doi.org/10.1214/16-ECP9}{doi:10.1214/16-ECP9}.

\bibitem{Lean4} L. de Moura and S. Ullrich, \emph{The Lean 4 theorem prover and programming language}, Automated
Deduction -- CADE 28, Lecture Notes in Comput. Sci. \textbf{12699}, Springer, 2021, 625--635.

\bibitem{LeCam} L. Le Cam, \emph{Asymptotic Methods in Statistical Decision Theory}, Springer, 1986.

\bibitem{Mathlib} The mathlib Community, \emph{The Lean mathematical library}, Proc. 9th ACM SIGPLAN Conf. on
Certified Programs and Proofs (CPP), 2020, 367--381.

\bibitem{McCoyWu} B. M. McCoy and T. T. Wu, \emph{Theory of a two-dimensional Ising model with random impurities.
I. Thermodynamics}, Phys. Rev. \textbf{176} (1968), 631--643.

\bibitem{MikoschWintenberger} T. Mikosch and O. Wintenberger, \emph{The cluster index of regularly varying
sequences with applications to limit theory for functions of multivariate Markov chains}, Probab. Theory Related
Fields \textbf{159} (2014), 157--196. \href{https://doi.org/10.1007/s00440-013-0504-1}{doi:10.1007/s00440-013-0504-1}.

\bibitem{MoulardToninelli} Q. Moulard and F. Toninelli, \emph{Dimers with layered disorder}, preprint, 2025.
\href{https://arxiv.org/abs/2507.11964}{arXiv:2507.11964}.

\end{thebibliography}
\end{document}